\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in,top=1in,bottom=1.02in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,enumitem,fancyhdr,xcolor}
\definecolor{ink}{RGB}{18,64,97}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true,
 pdfauthor={Tom Light},pdftitle={Fluctuations of quadratic random matching on cubes and tori}]{hyperref}
\setlist{leftmargin=*,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\la}{\lambda}
\newcommand{\wh}{\widehat}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\law}{\xrightarrow{\ \mathrm{law}\ }}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\detokenize{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{ink} 2 JANUARY 2027}\\[10pt]
{\LARGE\bfseries Fluctuations of quadratic random matching\\[4pt] on cubes and tori\par}
\vspace{8pt}
{\large Tom Light\par}
\end{center}
\begin{abstract}
We study the fluctuations of the squared Wasserstein distance from an empirical measure to its sampling law and between two independent empirical measures from the same law. For uniform sampling on a cube or flat torus with $n$ points in each sample, we center at the exact mean. In dimensions two and three the fluctuations on scale $1/n$ converge to a non-Gaussian quadratic form. In dimension four the limit is Gaussian on scale $\sqrt{\log n}/n$. In every fixed dimension $d\ge5$ the limit is Gaussian on scale $n^{-1/2-2/d}$ with a positive variance common to the cube and torus for each model. We also give a separate proof for smooth positive densities on closed surfaces and smooth planar domains, allowing unequal sample sizes. The estimates compare a collective derivative of the cost with a contraction of its Hoeffding kernels. In high dimensions a conditional insertion identity controls the dependence between the volumes of the allocation cells and the sample that determines them.
\end{abstract}

\section{The fluctuation problem}\label{sec:intro}
How much does the minimum cost of matching two point clouds change from one pair of samples to another? Even when both clouds come from the same uniform distribution, the answer depends on dimension. In the plane the mean total squared cost grows logarithmically, whereas its fluctuations remain of order one. At dimension four a logarithm enters the variance itself.

Let $M$ be $[0,1]^d$ with Euclidean distance or $\R^d/\Z^d$ with geodesic distance. Write $\mu$ for volume, and let $\mu_n,\nu_n$ be the empirical probability measures of two independent samples of $n$ independent points from $\mu$. For $b=1,2$, put
\[
 C_{n,1}=W_2^2(\mu_n,\mu),\qquad C_{n,2}=W_2^2(\mu_n,\nu_n),
 \qquad C_{n,b}^{\,\circ}=C_{n,b}-\E C_{n,b}.
\]
In the second model $n C_{n,2}$ is the minimum total squared length of a perfect bipartite matching. Denote by $\Lambda_j$, $j\ge1$, the positive eigenvalues of $-\Delta$ on $M$, counted with multiplicity, with Neumann conditions on the cube. Throughout, $d$ is fixed and logarithms are natural.
Here and below, for two finite measures of the same mass, we use
\[
 W_2^2(\alpha,\beta)
  =\inf_{\pi:\,\pi_1=\alpha,\ \pi_2=\beta}
     \int\operatorname{dist}(x,y)^2\,\pi(\dd x,\dd y),
\]
where $\pi_1,\pi_2$ denote the two marginals in this display. Thus the mass is included in the cost. For two equally weighted samples the formula for the perfect matching follows from the decomposition of a doubly stochastic matrix into a convex combination of permutation matrices.

Our two main results separate the role of dimension from that of the sampling law. Theorem~\ref{main} treats uniform sampling in all dimensions $d\ge2$. Theorem~\ref{surface} allows nonuniform sampling in dimensions one and two. The deterministic centering in Corollary~\ref{cor:shift} additionally uses an external result on the mean.
\newpage
\begin{thm}\label{main}
For either domain and either value of $b$, the following limits hold in distribution and with convergence of second moments. The $G_j$ are independent standard real Gaussians. The notation $\law$ denotes convergence in distribution.
\begin{align}
 n C_{n,b}^{\,\circ} &\law b\sum_{j\ge1}\frac{G_j^2-1}{\Lambda_j},
 &&d=2,3, \label{low}\\
 \frac{n}{\sqrt{\log n}} C_{n,b}^{\,\circ}
 &\law N\left(0,\frac{b^2}{16\pi^2}\right), &&d=4, \label{crit}\\
 n^{1/2+2/d} C_{n,b}^{\,\circ}
 &\law N(0,\sigma_{d,b}^2), &&d\ge5. \label{high}
\end{align}
The series in \eqref{low} converges in $L^2$ and has variance $2b^2\sum_j\Lambda_j^{-2}$. In \eqref{high}, $0<\sigma_{d,b}^2<\infty$ is independent of the choice of $M$. Formula \eqref{varianceformula} describes this constant by a convergent series.
\end{thm}

We state the result for surfaces separately. It includes the unit square, does not require that two samples grow at comparable rates, and has a proof independent of the high-dimensional argument.
\begin{thm}\label{surface}
Let $M$ be a smooth connected closed Riemannian surface with geodesic distance, a smooth bounded connected planar domain with Euclidean distance, or a rectangle with Euclidean distance. Let $P$ have a smooth strictly positive probability density $p$ with respect to volume, smooth and positive up to any boundary. For rectangles we assume here that $p$ is constant. Write $\lambda_j$ for the positive eigenvalues on $L^2(P)$ of
\[
 \mathcal L_p f=-p^{-1}\Div(p\nabla f)
\]
with Neumann conditions at the boundary. For one empirical sample of size $n_1$ compared to $P$, or two independent empirical samples from $P$ of sizes $n_1,n_2$, let $C$ be their squared Wasserstein distance. With $b$ the number of samples and $q=(\sum_{c=1}^b n_c^{-1})^{-1}$, as $\min_c n_c\to\infty$,
\begin{equation}\label{surflaw}
 q(C-\E C)\law\sum_{j\ge1}(G_j^2-1)/\lambda_j,
 \qquad q^2\Var C\longrightarrow 2\sum_{j\ge1}\lambda_j^{-2}.
\end{equation}
For two samples of equal size $n$, $q=n/2$, so multiplying the random variable in \eqref{surflaw} by two recovers the factor $b=2$ in \eqref{low} on the square. No limit of the ratio of sample sizes is required. The assertions hold also for a compact interval of positive length or a circle with smooth strictly positive density.
\end{thm}

\subsection{The problem and prior results}
Ledoux~\cite[eq.~(6)]{Ledoux} formulated a centered fluctuation conjecture and proved a limit for a regularized problem. His survey~\cite[pp.~624--625]{LedouxSurvey} describes the predicted quadratic functional. Del Barrio, Gonz\'alez-Sanz, Loubes and Rodr\'iguez-V\'itores~\cite[Problem~3, eq.~(42)]{Survey} ask for the unit-square law and its extension in dimension. Theorem~\ref{main} gives the cube answer, including the change of normalization in dimensions four and higher. The law of the two-sample cost under a common sampling distribution is also relevant to testing~\cite[pp.~1569--1570]{Test}. Theorem~\ref{surface} also covers smooth positive densities on closed surfaces and smooth planar domains, and arbitrary diverging sample sizes. Both theorems center at the exact expectation. We do not address estimation of that centering or general high-dimensional sampling laws.

In particular, on $[0,1]^2$ the one-sample answer is
\[
 \sum_{k\in\{0,1,\ldots\}^2\setminus\{0\}}
 \frac{G_k^2-1}{\pi^2|k|^2}.
\]
Here each nonconstant cosine product has its own independent $G_k$. In dimension $d\ge4$, let $a_n$ be the multiplier of $C^\circ_{n,b}$ in \eqref{crit} or \eqref{high}. Then $a_n/n\to0$. For each $\varepsilon>0$ and fixed $K$, eventually
\[
 \PP(|nC_{n,b}^\circ|\le K)\le \PP(|a_n C_{n,b}^\circ|\le\varepsilon).
\]
Take the upper limit and then let $\varepsilon\downarrow0$. The limiting Gaussian has no atom at zero. Thus the normalization in (42) of~\cite{Survey} ceases to give a tight sequence at dimension four.

The study of the scale of the mean goes back to the planar work of Ajtai, Koml\'os and Tusn\'ady~\cite{AKT}. Caracciolo, Lucibello, Parisi and Sicuro~\cite{CLPS} proposed a Poisson equation description of the quadratic problem. Ambrosio, Stra and Trevisan~\cite{AST} and Ambrosio and Glaudo~\cite{AG} established precise planar mean asymptotics. For higher dimensions see Goldman and Trevisan~\cite{GT}. Recent results of Xu~\cite{Xu} and Goldman, Grotto and Trevisan~\cite{GGT} concern more precise expansions of expected costs. A bound on the error in expectation alone does not identify the centered random variable.

For $b=1$ on the flat torus, Feng and Mordant~\cite{FM} already obtained the laws and variance asymptotics in dimensions two through four. In dimensions five and above Feng~\cite{Feng} obtained asymptotic normality with normalization by the actual standard deviation and matching bounds on the variance. We use the Hoeffding and Fourier perspective of~\cite{FM}, especially their Section~2.3 on recovering the variance at one order. Translation invariance on the torus makes the first projection of the cost vanish there. The cube has no such symmetry. We keep the first projection throughout the comparison and estimate it together with the other orders. We give a common proof for cubes and tori, handle the bipartite model and obtain the existence and domain independence of the high-dimensional variance constant. None of the distributional conclusions of~\cite{FM,Feng} is used as an input.
In particular the non-Gaussian to Gaussian transition is already present in the one-sample results on the torus. Our question in the two-sample setting concerns the cost of one optimal permutation. Averaging a single matched edge over the observations suffices to compute its expectation. It does not give the joint law of edges needed for the fluctuations.

There is a useful consequence of combining the mean expansion with the distributional limit. This also clarifies what is required if the exact centering is unavailable.
\begin{cor}\label{cor:shift}
For uniform sampling on the unit square, put
\[
 X_\square=\sum_{k\in\{0,1,\ldots\}^2\setminus\{0\}}
                (G_k^2-1)/(\pi^2|k|^2).
\]
Using the mean expansion in Xu~\cite[Corollary~2]{Xu}, one has, for $b=1,2$,
\[
 nC_{n,b}-\frac{b}{4\pi}\log n\ \law\ d_{\square,b}+bX_\square,
 \qquad
 d_{\square,b}=\lim_{n\to\infty}
   \left(n\E C_{n,b}-\frac{b}{4\pi}\log n\right).
\]
\end{cor}
\begin{proof}
The square has area one, constant density one and four convex corners. In the notation of the cited corollary its two mean costs $S_n^M$ and $C_n^M$ equal $n\E C_{n,1}$ and $n\E C_{n,2}$, respectively. The area and the density integral in that formula are $1$ and $0$. Hence both displayed deterministic limits exist. Write the random expression as $nC_{n,b}^{\circ}$ plus its mean and apply \eqref{low}.
\end{proof}
Only this corollary uses the mean expansion of~\cite{Xu}. In particular, a calculation of the numerical values of $d_{\square,b}$ is unnecessary for either main theorem.

\subsection{How to read the proofs}
The argument begins with an estimate for a function of independent observations. Center it separately in different subsets of its variables. This gives orthogonal terms indexed by subsets, and the number of variables in a term is its \emph{order}. A derivative moving all points of one sample along the same vector field has a part that lowers this order by one. Permutation symmetry makes the different contributions to that part add with the same sign. Lemma~\ref{op} counts their multiplicities. Proposition~\ref{compare} turns this count into a bound for a variance.

For the unit square or for surfaces it suffices to read Sections~\ref{sec:spectral} and~\ref{sec:surfaces} alone after the introduction. The proof uses only a logarithmic upper bound on the expected total cost. In particular it does not use a comparison of two nearby large expected costs. Corollary~\ref{square} computes the contribution of the boundary to the limiting variance on the square.

For the full range of dimensions we rescale distances by $L=n^{1/d}$. On the new domain $Q$ the total cost $F=nL^2 C_{n,b}$ admits a quadratic approximation $H$. Sections~\ref{sec:base} and~\ref{sec:moments} supply the required geometric bounds. In Section~\ref{sec:low} we compare the following sizes, where $\asymp$ means upper and lower bounds by positive constant multiples for large $n$.
\[
\begin{array}{c|c|c}
 d&\Var H&\text{upper bound for }\E|F^\circ-H|^2\\ \hline
 2&\asymp L^4&O(n(1+\log n)^C)\\
 3&\asymp L^4&O(n)\\
 4&\asymp n\log n&O(n)\\
 \ge5&\asymp n&O(n)
\end{array}
\]
In the last row the error could carry a positive fraction of the variance. To settle this case we control two tails. Equation~\eqref{order} discards high orders of the orthogonal expansion. For each remaining order, Proposition~\ref{localkernels} controls configurations whose points are far apart. The underlying allocation appears in Section~\ref{sec:alloc}. The passage to the original samples in Section~\ref{sec:transfer} uses a recursion for the cell volumes. Section~\ref{sec:clt} then proves the central limit theorem and the strict positivity of the variance.

\paragraph{Notation.}
We reserve $C_{n,b}$ for the random cost and write $U^\circ=U-\E U$ for centering. A constant denoted by $C$ in an estimate may change from line to line. It is independent of sample sizes and cutoff parameters unless a dependence is indicated. The letter $b$ counts the random samples. We call the sample of an observation its color. For nonnegative quantities we write $a\lesssim b$ for $a\le Cb$, with subscripts allowing dependence on additional fixed parameters. The following distinctions matter for the normalizations.
\[
\begin{array}{l|l}
 n_c,\ \epsilon_c&\text{size and sign of color }c,\quad\epsilon_1=1,\ \epsilon_2=-1\\
 \xi_i,\ Z_{c,e}&\text{one observation and a normalized sum of mode }e\\
 P,\ E_i,\ C_i&\text{sampling law, integration in variable }i,\ I-E_i\\
 G_S,\ P_m G&\text{projection on labels }S,\ \text{sum of projections of order }m\\
 \mathcal E(G)&\text{expected sum of squared gradients in all observations}\\
 Q,\ dx,\ P(\dd x)&\text{rescaled region, volume of mass }n,\ dx/n\text{ on }Q\\
 \Lambda_j,\ \lambda_e&\text{unit-domain eigenvalue and eigenvalue on the working domain}\\
 \phi,\ T,\ m_j&\text{spatial potential, allocation, and volume assigned to site }j
\end{array}
\]
The symbols $Q,L,F$ refer to the rescaled problem starting in Section~\ref{sec:base}. Section~\ref{sec:surfaces} works throughout on a fixed domain.

\section{Variance estimates for symmetric statistics}\label{sec:spectral}

Consider $b$ independent samples, each with law $P$ and with $n_c$ independent observations in color $c$. Label all observations $\xi_i$, write $c(i)$ for their color and abbreviate $c(i)=c$ by $i\in c$. We use $L^2$ norms with respect to their joint probability law. If only a subset of arguments is present, the missing integrations have factor one.

\subsection{Keeping track of the variables}

For a square-integrable statistic $G$, let $E_iG$ integrate the $i$th variable against $P$, holding all the others fixed. The maps $E_i$ and $C_i=I-E_i$ are complementary orthogonal projections. Projections in different coordinates commute. Expanding $\prod_i(E_i+C_i)$ gives the Hoeffding decomposition
\begin{equation}\label{hoe}
 G=\sum_S G_S,\qquad
 G_S=\prod_{i\in S}C_i\prod_{i\notin S}E_iG,\qquad
 P_mG=\sum_{|S|=m}G_S .
\end{equation}
Each $G_S$ depends only on the variables in $S$ and has integral zero in each one of them separately. Such a function of its active variables is called \emph{canonical}. For instance
\[
 G_{\{i,j\}}=\E[G\mid\xi_i,\xi_j]-\E[G\mid\xi_i]
                -\E[G\mid\xi_j]+\E G.
\]
If $S\ne S'$, pick a label in the symmetric difference. Integrating in that variable gives $\E G_S G_{S'}=0$. Since $G_\varnothing=\E G$, we have $\Var G=\sum_{m\ge1}\|P_mG\|_2^2$.

We will use a real orthonormal basis in $L^2(P)$ consisting of the constant $1$ and smooth mean-zero functions $e$. We assume that for each such $e$ there is a positive $\lambda_e$ such that
\begin{equation}\label{forms}
 \int\nabla e\cdot\nabla f\,\dd P=\lambda_e\int e f\,\dd P,\qquad
 \int|\nabla f|^2\dd P=\sum_e\lambda_e\left|\int fe\,\dd P\right|^2
 \quad(f\in H^1).
\end{equation}
These are the integration by parts and energy identities of the Neumann or closed Laplacian for the sampling law. We verify the applicable choice on each domain below. Gradients on a manifold use its metric. All sums over modes omit the constant, and we assume that each bounded eigenvalue interval contains finitely many modes with multiplicity. Set $\lambda_*=\min_e\lambda_e>0$.

For a statistic in the product Sobolev space define
\[
 \mathcal E(G)=\sum_i\E|\nabla_iG|^2,\qquad
 \|G\|_-^2=\sum_{m\ge0}\frac{\|P_mG\|_2^2}{m+1}.
\]
Assume that $G$ is symmetric under permutations within each color. To test where its variance lies in space, move the points of color $c$ along the vector field $\nabla e/\lambda_e$. Put
\begin{align*}
 D_{c,e}G&=\frac1{\sqrt{n_c}}\sum_{i\in c}
       \frac{\nabla e(\xi_i)}{\lambda_e}\cdot\nabla_iG,
 & A_{c,e}G&=\frac1{\sqrt{n_c}}\sum_{i\in c}E_i[e(\xi_i)G],\\
 B_{c,e}G&=D_{c,e}G-A_{c,e}G.
\end{align*}
The first identity in \eqref{forms} says that $A$ integrates each summand in $D$ in the moving variable. Consequently, on a term $G_S$, $A$ removes a variable and $B$ retains it. The next calculation gives the multiplicity of this removal, including the case of unequal samples.

\begin{lem}\label{op}
Let $r_c(S)=|S\cap c|$ and $u_{S,i,e}=E_i[e(\xi_i)G_S]$ for $i\in S$. For $m\ge1$,
\begin{equation}\label{Aexact}
 \|P_{m-1}A_{c,e}G\|_2^2=
 \sum_{|S|=m}\frac{n_c-r_c(S)+1}{n_c}
        \sum_{i\in S\cap c}\|u_{S,i,e}\|_2^2 .
\end{equation}
Moreover, for every finite set of modes $I$,
\begin{equation}\label{Best}
 \sum_{c}\sum_{e\in I}\|B_{c,e}G\|_-^2
 \le \sum_c\frac{\mathcal E_c(G)}{n_c}
              \sum_{e\in I}\frac{\|\nabla e\|_\infty^2}{\lambda_e^2},
 \qquad \mathcal E_c(G)=\sum_{i\in c}\E|\nabla_iG|^2 .
\end{equation}
The following identities do not require symmetry.
\begin{align}
 \sum_{i\in S}\sum_e\|u_{S,i,e}\|_2^2&=|S|\|G_S\|_2^2,\label{parsed}\\
 \sum_S\sum_{i\in S}\sum_e\lambda_e\|u_{S,i,e}\|_2^2&=\mathcal E(G).\label{parseg}
\end{align}
\end{lem}

\begin{proof}
Fix the output set $T$ of size $m-1$. The only inputs contributing to $(A_{c,e}G)_T$ are $S=T\cup\{i\}$ for $i\in c\setminus T$. For any two such labels, interchange them in $G$ and then integrate out the added variable. The outputs are identical functions on $T$. With $k_T=n_c-|T\cap c|$, their sum therefore satisfies
\[
 \left\|\frac{1}{\sqrt{n_c}}\sum_{i\in c\setminus T}
         u_{T\cup\{i\},i,e}\right\|_2^2
    =\frac{k_T}{n_c}\sum_{i\in c\setminus T}
           \|u_{T\cup\{i\},i,e}\|_2^2 .
\]
When $k_T=0$ both sides vanish. For example, keeping a single label of the same color gives $n_c-1$ equal contributions. Different $T$ give orthogonal outputs by canonicity. Summing and using $k_T=n_c-r_c(S)+1$ proves \eqref{Aexact}.

For the part that preserves the order we have the explicit formula
\[
 (B_{c,e}G)_S=
 \frac1{\sqrt{n_c}}\sum_{i\in S\cap c} C_i
       \left[\frac{\nabla e(\xi_i)}{\lambda_e}\cdot\nabla_iG_S\right].
\]
Indeed the centering in $i$ uses \eqref{forms} and integration in any other active variable commutes with $\nabla_i$. These assertions hold for weak derivatives by testing against smooth functions and using Fubini. By contraction of $C_i$ and Cauchy--Schwarz for the sum, the squared norm is at most
\[
 \frac{|S|}{n_c}\frac{\|\nabla e\|_\infty^2}{\lambda_e^2}
        \sum_{i\in S\cap c}\E|\nabla_iG_S|^2 .
\]
For fixed $i$ the gradients $\nabla_i G_S$ for different $S$ containing $i$ are orthogonal. An index in the symmetric difference is necessarily different from $i$ and integration in that index still gives zero. Hence
$\sum_{S\ni i}\E|\nabla_iG_S|^2=\E|\nabla_iG|^2$.
The factor $|S|$ above is absorbed by $|S|+1$ in $\|\cdot\|_-^2$. This proves \eqref{Best}. Finally, in variable $i\in S$, ordinary Parseval gives $\sum_e\|u_{S,i,e}\|_2^2=\|G_S\|_2^2$, as the constant coefficient vanishes. The second identity of \eqref{forms} gives the corresponding weighted sum $\E|\nabla_iG_S|^2$. Sum these equalities to obtain \eqref{parsed} and \eqref{parseg}.
\end{proof}

\subsection{A comparison principle}

A product of two mean-zero modes on distinct observations belongs to order two. A sum of such products also belongs to order two. The comparison below controls the error even if the original statistic has arbitrarily high orders.
\begin{prop}\label{compare}
Let $N_*=\min_c n_c\ge4$, $D>0$ and $I=\{e:\lambda_e\le D\}$. Suppose $V$ is symmetric within colors and belongs to $H^1$. Let $H$ be a symmetric sum of terms $a_{ijef}e(\xi_i)f(\xi_j)$ with deterministic coefficients, $i\ne j$ and $e,f\in I$. Then
\begin{align}\label{comp}
 \|V^\circ-H\|_2^2\le {}&
  2\sum_c\sum_{e\in I}\|D_{c,e}V-A_{c,e}H-B_{c,e}V\|_-^2 \nonumber\\
 &+\left(D^{-1}+\frac{2}{N_*\lambda_*}\right)\mathcal E(V).
\end{align}
\end{prop}
\begin{proof}
Put $G=V^\circ-H$. It has no constant term. On $1\le m\le N_*/2$, divide \eqref{parsed} by $m$ and split the frequency sum. In the part with $e\in I$ the factor in \eqref{Aexact} is at least $1/2$. Thus that part, summed over these orders, is at most
\[
 2\sum_c\sum_{e\in I}
 \sum_{1\le m\le N_*/2}\frac{\|P_{m-1}A_{c,e}G\|_2^2}{m}.
\]
Since the output order is $m-1$, the denominator is exactly the weight defining $\|\cdot\|_-^2$. Substituting $A_{c,e}G=D_{c,e}V-A_{c,e}H-B_{c,e}V$ gives the first line of \eqref{comp}.

For $e\notin I$, contraction in an active variable annihilates the corresponding term of $H$ by orthogonality. Use $1/m\le1$ and $1\le\lambda_e/D$ in \eqref{parsed}, then \eqref{parseg} for $V$, to get the bound $\mathcal E(V)/D$. For $m>N_*/2$ we have $m>2$, so $G_S=V_S$. Use $1/m\le2/N_*$ and $1\le\lambda_e/\lambda_*$ for all frequencies. This gives the last term of \eqref{comp}. All series in these bounds have nonnegative summands.
\end{proof}

\subsection{The diagonal correction}

For weights $w_i$ constant within each color put
\[
 Z_e(w)=\sum_iw_i e(\xi_i),\qquad Z_{c,e}=n_c^{-1/2}\sum_{i\in c}e(\xi_i),
 \qquad
 H_I(w)=\sum_{i\ne j}w_i w_j\sum_{e\in I}\frac{e(\xi_i)e(\xi_j)}{\lambda_e}.
\]
The pairs are ordered. Let $w^{(c)}$ be the common value of $w_i$ in color $c$. We record two identities used in both proofs.
\begin{align}
 \Var H_I(w)&=2\left[\left(\sum_i w_i^2\right)^2-\sum_i w_i^4\right]
                 \sum_{e\in I}\lambda_e^{-2},\label{varw}\\
 A_{c,e}H_I(w)&=\frac{2\sqrt{n_c}\,w^{(c)}}{\lambda_e} Z_e(w)
           -\frac{2(w^{(c)})^2}{\lambda_e} Z_{c,e}
           \qquad(e\in I).\label{contractw}
\end{align}
In the square of $H_I(w)$ any index appearing only once integrates to zero. The only surviving ordered pairs are equal or reversed, and both modes must coincide. This gives \eqref{varw}. For \eqref{contractw}, integrate one active index $i$ against $e(\xi_i)$. The two possible positions of $i$ give $2w_i[Z_e(w)-w_i e(\xi_i)]/\lambda_e$. Summing over $i\in c$ and dividing by $\sqrt{n_c}$ gives the formula. Keeping the second term is important on a cube, where the sum of the diagonal values of the kernel need not be deterministic.

\section{The fluctuation law on surfaces}\label{sec:surfaces}
We prove Theorem~\ref{surface}. The proof works on the fixed domain. We first bound the expected transport cost by heat smoothing. This gives control of its gradients. We then compare the centered cost to a quadratic statistic with a cutoff well below the number of observations. For sharper results on the mean see~\cite{AGT}.

\subsection{Spectral estimates and the cost of smoothing}
The form $\int|\nabla f|^2\dd P$ on $H^1(M)$ is closed because $p$ is bounded above and bounded away from zero. Compactness of the embedding into $L^2(P)$ gives a discrete spectrum for its self-adjoint operator. Integration by parts identifies it with $\mathcal L_p$ with the stated boundary condition. Connectedness makes the constants its entire kernel. The spectral theorem for the form gives both identities in \eqref{forms}. Order the positive eigenvalues increasingly, including repetitions.
For a real orthonormal basis of nonconstant eigenfunctions $e$ with eigenvalue $\lambda_e>0$, we will use
\begin{equation}\label{elliptic}
 \#\{e:\lambda_e\le D\}\le C_M D,\qquad
 \|e\|_{C^2}\le C_M(1+\lambda_e)^2\qquad(D\ge1).
\end{equation}
The constants here may depend on $p$. The first estimate follows from the ordinary Laplace eigenvalue count (Weyl's law) and min--max comparison using upper and lower bounds on $p$. For the second, the elliptic $H^{k+2}$ estimate for the homogeneous Neumann or closed problem, applied with $k=0,2$, bounds the $H^4$ norm by $C_M(1+\lambda_e)^2$. Use the Sobolev embedding in dimension at most two. On rectangles both bounds follow directly from the cosine basis. On smooth planar domains we may use a bounded extension in $H^4$ to take Euclidean Taylor remainders along segments leaving the domain.
In particular, counting in the intervals $(2^j,2^{j+1}]$ gives $\sum_e\lambda_e^{-2}<\infty$. Also, for $D\ge1$,
\[
 \sum_{\lambda_e\le D}\frac{\|e\|_{C^2}^2}{\lambda_e^2}
 \le C_M D^3 .
\]
Indeed the summand is at most $C_M D^2$ by the spectral gap, and there are at most $C_M D$ terms. In the planar case the norm in this estimate can include the chosen extension.

We give the needed upper bound on the mean for completeness. For $N$ independent observations, run the reversible heat semigroup $P_t=\exp(-t\mathcal L_p)$ from the empirical measure $\widehat P_N$, writing the resulting density relative to $P$ as $f_t$. This semigroup preserves $P$ and has a smooth kernel for $t>0$, also seen from \eqref{elliptic} and the spectral expansion. Positivity and preservation of constants follow from the heat equation maximum principle, or the cosine heat kernel on a rectangle. The expected cost of this coupling is $O(t)$. Indeed, choose finitely many smooth functions $g_i$ with
$\operatorname{dist}(x,y)^2\le C\sum_i(g_i(x)-g_i(y))^2$.
In Euclidean domains use coordinates. On a closed manifold use a smooth embedding into Euclidean space, whose inverse on its image is Lipschitz by the local rank condition and compactness away from the diagonal. For each function the stationary mean square increment is
$2\langle g_i,(I-P_t)g_i\rangle_P\le2t\int|\nabla g_i|^2\dd P$ by the spectral theorem for the Dirichlet form.
To see why this gives an estimate on the empirical coupling, choose an index uniformly and start the heat flow at that observation. Averaging over the observations gives the stationary initial distribution $P$.

We record the action bound for the second leg of the transport. If $f\ge0$ has integral one and belongs to $L^2(P)$, solve $\mathcal L_p u=f-1$ with $\int u\dd P=0$. For $0\le s<1$ set
\[
 a(s)=1-(1-s)^2,\qquad
 \rho_s=p(1-a(s)+a(s)f),\qquad j_s=a'(s)p\nabla u .
\]
Here $\rho_s$ is a density relative to volume. The equation $\partial_s\rho_s+\Div j_s=0$ follows from $\Div(p\nabla u)=-p(f-1)$. The normal flux vanishes in the weak formulation, so in Euclidean domains the same equation holds after extension by zero. The boundary values in time are $p$ and $pf$. By the dynamic transport bound of Benamou and Brenier~\cite{BB},
\begin{equation}\label{action}
 W_2^2(P,fP)\le\int_0^1\!\int\frac{|j_s|^2}{\rho_s}\dd\mathrm{vol}\dd s
 \le4\int|\nabla u|^2\dd P
 =4\sum_e\frac{|\langle f,e\rangle_P|^2}{\lambda_e}.
\end{equation}
The middle step uses $\rho_s\ge p(1-s)^2$ and $a'(s)=2(1-s)$. For smooth positive-time heat densities on a closed manifold the first inequality follows directly by integrating $j_s/\rho_s$ up to time $1-\delta$. Cauchy--Schwarz bounds the squared distance of each trajectory by its integrated squared speed. Now let $\delta\downarrow0$, using weak convergence and compactness. The metric in the planar result is Euclidean, so allowing all paths in the surrounding Euclidean space is legitimate even when the domain is nonconvex.

We detail the Euclidean action bound for the weak flux used here and later. Embed the support in a flat torus of side greater than four times its diameter, so endpoint distances are unchanged. Convolve the zero-extended pair $(\rho_s,j_s)$ in space with a smooth positive heat kernel at time $\delta>0$. This preserves the continuity equation. For the convolutions $(\rho_s^\delta,j_s^\delta)$, Cauchy--Schwarz with weights $\rho_s$ gives
\[
 |j_s^\delta|^2/\rho_s^\delta
 \le \big(|j_s|^2/\rho_s\big)^\delta
\]
with the value zero where both original fields vanish. The smoothed density is bounded below by the kernel minimum times the common mass, which we may assume positive. In this interpolation both smoothed fields are smooth in time and space. The flow of $j_s^\delta/\rho_s^\delta$ carries the smoothed initial density to the smoothed final density by the continuity equation and uniqueness along characteristics. Integrating squared speeds as above gives the bound for their transport. Let $\delta\downarrow0$ and use lower semicontinuity of the cost, obtained by taking a weak limit of the endpoint couplings on the compact torus. This proof works for any common finite mass, including the histograms used below.

For $f=f_t$, the coefficient of $e$ is $e^{-t\lambda_e}N^{-1}\sum_{i=1}^N e(\xi_i)$, of second moment $e^{-2t\lambda_e}/N$. Taking $t=1/N$ in the two legs and using $(a+b)^2\le2(a^2+b^2)$ gives
\[
 \E W_2^2(\widehat P_N,P)
 \le C_M\left(\frac1N+\frac1N\sum_e\frac{e^{-2\lambda_e/N}}{\lambda_e}\right)
 \le C_M\frac{1+\log N}{N}.
\]
The last sum costs a constant on each dyadic eigenvalue interval up to $N$, followed by a summable exponential tail.

\subsection{Derivatives of the optimal value}
Let $V=qC$ with the notation of Theorem~\ref{surface}. The triangle inequality through $P$ gives $\E V\le C_M\log(2q)$ for $q\ge1$, since $q\le n_c$ and $(1+\log u)/u$ decreases on $[1,\infty)$. Write $\gamma_c$ for an optimal probability plan oriented from color $c$ to its target. For two colors take a plan and its transpose. Write $v(x,y)$ for the initial velocity of a minimizing geodesic on the unit time interval or $y-x$ in Euclidean space.

Here is the differentiation argument, including the case when the optimizer depends discontinuously on the observations. Moving one site by distance $h$ while keeping its assigned mass changes the competitor cost by at most $2\diam(M)h/n_c$. Reversing the comparison shows that $V$ is Lipschitz and hence differentiable almost everywhere. Sites are almost surely distinct and in the interior. For such a site $i\in c$ let $\gamma_{c,i}$ be its conditional target law, of mass one. At differentiability points,
\begin{equation}\label{site}
 \nabla_i V=-\frac{2q}{n_c}\int v(\xi_i,y)\,\gamma_{c,i}(\dd y).
\end{equation}
Indeed the fixed-plan cost is an upper bound with equality at the base point. Its derivative agrees with the derivative of the value there by taking both signs of the increment. On a closed manifold the cut locus of a fixed point has volume zero. Conditional on the source point, no independent target site lies there almost surely. For an absolutely continuous target the conditional law at an atom is dominated by $n_c$ times that target, so the cut locus is still null. Away from it the first variation of squared distance gives $-2v$ and the Lipschitz bound justifies differentiation inside the integral.

By Jensen's inequality, summing \eqref{site} in one color gives at most $4q^2 C/n_c$ for the sum of squared gradients. Sum in $c$ and use $\sum_c1/n_c=1/q$. The tensor Poincar\'e inequality follows by combining \eqref{parsed} and \eqref{parseg} with $\lambda_e\ge\lambda_*$. We obtain
\begin{equation}\label{Venergy}
 \mathcal E(V)\le4\E V,\qquad
 \E V^2\le(\E V)^2+\lambda_*^{-1}\mathcal E(V)\le C_M\log^2(2q).
\end{equation}

\subsection{Cancellation and passage to the limit}
Choose $w_i=\epsilon_{c(i)}\sqrt q/n_{c(i)}$, so $\sum_i w_i^2=1$. Set $I=\{e:\lambda_e\le D\}$ and $H_D=H_I(w)$. For an eigenfunction $e$,
\[
 D_{c,e}V=-\frac{2q}{\sqrt{n_c}\lambda_e}
        \int\nabla e(x)\cdot v(x,y)\dd\gamma_c,\qquad
 \int(e(x)-e(y))\dd\gamma_c=\frac{\epsilon_c}{\sqrt q}Z_e(w).
\]
The second equality uses $\int e\dd P=0$ in the one-sample case. Taylor expansion along the segment or geodesic bounds $|e(y)-e(x)-\nabla e(x)\cdot v|$ by $C_M\|e\|_{C^2}|v|^2$. Integrate and apply \eqref{contractw} to get, for $e\in I$,
\begin{align*}
 D_{c,e}V&=\frac{2\epsilon_c\sqrt{q/n_c}}{\lambda_e}Z_e(w)+\mathcal R_{c,e},
 &|\mathcal R_{c,e}|&\le\frac{C_M\|e\|_{C^2}V}{\sqrt{n_c}\lambda_e},\\
 A_{c,e}H_D&=\frac{2\epsilon_c\sqrt{q/n_c}}{\lambda_e}Z_e(w)
                -\frac{2q}{n_c^2\lambda_e}Z_{c,e}.
\end{align*}
The leading terms cancel for each mode and color separately. For the three remaining terms in the first line of \eqref{comp} use $\|\cdot\|_-\le\|\cdot\|_2$ for the first two, and \eqref{Best} for the third. Their sums of squared norms are bounded respectively by
\[
 C_M D^3\E V^2/q,\qquad 4q^2\sum_c n_c^{-4}\sum_e\lambda_e^{-2},
 \qquad C_M D^3\mathcal E(V)/q.
\]
Here $\E Z_{c,e}^2=1$ and the middle expression is $O(q^{-2})$. Using the squared triangle inequality with factor three, $N_*\ge q$ and \eqref{Venergy}, we get
\begin{equation}\label{surfaceerr}
 \E|V^\circ-H_D|^2\le C_M\left(
   \frac{D^3\log^2(2q)}q+\frac{\log(2q)}D\right).
\end{equation}
Both terms tend to zero for $D=q^{1/4}$.

For a fixed finite list of modes the vector $(Z_e(w))_e$ has identity covariance. Every linear combination is a sum of independent mean-zero variables bounded individually by a constant times $\max_i|w_i|\le q^{-1/2}$. Thus the Lindeberg condition holds, and the Cram\'er--Wold theorem gives independent standard normal limits. The contribution of one mode to $H_D$ is
\[
 \lambda_e^{-1}\left[Z_e(w)^2-\sum_i w_i^2 e(\xi_i)^2\right].
\]
The subtracted sum has mean one and variance at most $\|e\|_\infty^4\sum_iw_i^4\to0$. Hence every fixed truncation has the stated limit. For the omitted modes above any fixed $K$ the variance is bounded by $2\sum_{\lambda_e>K}\lambda_e^{-2}$ by \eqref{varw}. The same bound holds for the limiting series. Letting $K$ increase proves convergence in law, for instance by testing against bounded Lipschitz functions. Formula \eqref{varw} gives convergence of the second moment of $H_D$ directly. The reverse triangle inequality in $L^2$ and \eqref{surfaceerr} transfer it to $V^\circ$. This completes the proof of Theorem~\ref{surface}.

\subsection{The square and the torus give different laws}
For a domain in Theorem~\ref{surface}, denote the limiting random variable in \eqref{surflaw} by $X_M$. The normalization by $q$ makes it the same for one and two samples. For the next comparison take the uniform laws on the unit square $S$, the flat unit torus $T$ of dimension two and the unit interval $I$.

\begin{cor}\label{square}
For every integer $r\ge2$ the cumulants satisfy
\[
 \kappa_r(X_S)=4^{r-1}\kappa_r(X_T)+\kappa_r(X_I).
\]
In particular
\[
 \Var X_S=4\Var X_T+\frac1{45}.
\]
All three laws are non-Gaussian. For two samples of size $n$ and the normalization $n$ in place of $q$, each variance is multiplied by four.
\end{cor}
\begin{proof}
For real $t$ with $2|t|<\lambda_1$ the log moment generating function is
\[
 \log\E\exp(tX_M)
 =\sum_j\left[-\frac{t}{\lambda_j}
           -\frac12\log\left(1-\frac{2t}{\lambda_j}\right)\right]
 =\sum_{r\ge2}\frac{2^{r-1}t^r}{r}\sum_j\lambda_j^{-r}.
\]
Indeed both series converge absolutely by the square summability of the reciprocal eigenvalues. The finite products pass to the limit by uniform integrability, using the same bound at $(1+\delta)t$ for small $\delta>0$. Thus $\kappa_r=2^{r-1}(r-1)!\sum_j\lambda_j^{-r}$, in particular $\kappa_3>0$.

The square has eigenvalues $\pi^2|k|^2$ for nonzero $k$ in the closed nonnegative quadrant of $\Z^2$, while the torus has eigenvalues $4\pi^2|k|^2$ on the entire nonzero lattice. With the factor $4^{r-1}$, each lattice point contributes one quarter of its weight at the square frequency. The four sign choices thus account for each interior point of the quadrant. For each positive integer $j$ the four axial points of radius $j$ account for only one of the two axial points in the quadrant. The missing contribution is exactly the interval sum. Finally $2\sum_{j\ge1}(\pi j)^{-4}=1/45$, and $n/q=2$ for two equal samples.
\end{proof}

\section{Normalization, allocations and an insertion identity}\label{sec:base}
We now return to Theorem~\ref{main} and take $d\ge2$. Put $L=n^{1/d}$, so that the rescaled volume is $L^d=n$. All coordinates in the rest of the paper are rescaled unless the unit domain is specified.
Write $Q=LM$ and $P=dx/n$ on $Q$. In the scaled coordinates use $X_1,\ldots,X_n$ and, when $b=2$, $Y_1,\ldots,Y_n$ for the samples. Write
\begin{equation}\label{norm}
 F=nL^2 C_{n,b},\qquad F^\circ=F-\E F .
\end{equation}
Thus $F$ is a total cost with unit masses. An optimal plan $\pi$ is oriented from the sample being differentiated toward the other marginal. In model 1 the other marginal is $dx$. Displacements on a torus always use shortest lifts, with a measurable convention for ties. All cost gradients below hold almost everywhere. Constants may depend on $d$ and on fixed moment orders.
\subsection{Allocation to sites of prescribed masses}
For distinct sites $y_j$ and positive masses $m_j$ of sum $n$, an optimal allocation $T$ of $dx$ to $\eta=\sum_jm_j\delta_{y_j}$ minimizes $|x-y_j|^2+q_j$ at each $x$, with distances interpreted on $Q$. We normalize the potential
\begin{equation}\label{pot}
 \phi(x)=\min_j\{\operatorname{dist}(x,y_j)^2+q_j\},\qquad
 \int_Q\phi=0,\qquad \nabla\phi(x)=2(x-T(x)).
\end{equation}
Indeed, maximize the integral of the minimum minus $\sum_jm_jq_j$. With $\min q=0$ this objective tends to $-\infty$ as $\max q\to\infty$. The tie sets have measure zero, so the derivatives give the prescribed volumes. The dual inequality forces any optimizer to use the same cells. The gradient then determines the normalized potential. When there are $n$ sites we use both unit masses and
\begin{equation}\label{marks}
 m_j=n\omega_j/\textstyle\sum_i\omega_i,\qquad \omega_i\ \text{independent exponential variables of mean one},
\end{equation}
independent of the sites. We call \eqref{marks} the Dirichlet model.
For fixed sites the potentials and volumes used here can be chosen measurably. In the finite-dimensional dual maximization restrict the prices by fixing their minimum at zero. At a maximizer each price lies in $[0,\diam(Q)^2]$ since each cell has positive volume. The potential is unique after centering by \eqref{pot} and connectedness. Evaluating it on each positive-volume cell also fixes every price difference. Maximizing on successively finer finite grids in that compact box therefore gives measurable approximants converging to the maximizer. For the insertion costs below measurability follows directly from a finite minimum.

In the cube, reflect the sites, prices and cells in each face, then repeat with period $2L$ in each coordinate. The extension of $\phi$ is the minimum of the Euclidean quadratics over all reflected sites, since the nearest copy to a point in the original cube lies there. For the torus the same statement uses translates of period $L$. In either extension $|x|^2-\phi(x)$ is convex and the lifted plan, also with orientation reversed, is cyclically monotone.
Explicitly, cyclic monotonicity means that for any finite list $(x_i,y_i)$ in the support, replacing the $y_i$ cyclically by the next ones cannot decrease the sum of squared distances. For the lift this follows by summing the price inequalities, since the sum of the prices is unchanged. Passing to the closed support uses continuity of the cost.

\subsection{A weighted form of Xu's counting argument}
Fix $n\ge2$ distinct targets and $N=n-1$ independent base points $U=(U_1,\ldots,U_N)$ of law $P$. Let $D_j$ be the minimum cost of assigning the base to all targets except $j$. For a final point $x$ the cost and its cells are
\[
 f_U(x)=\min_j\{c_j(x)+D_j\},\qquad
 B_j=\{x:\ j\text{ minimizes this expression}\},\quad m_j=|B_j|,
\]
where $c_j(x)=\operatorname{dist}(x,y_j)^2$. Ties may be broken by index. The following identity includes the dependence of the cell masses on the base.
\begin{lem}\label{xu}
Let $J=(j_1,\ldots,j_k)$ be a list of targets with repetitions, and $W_J=\prod_{a=1}^k m_{j_a}$. For every bounded symmetric test $H$ of $N+k$ points,
\begin{equation}\label{tilt}
 \E_U\int_{\prod_a B_{j_a}}H(U,z_1,\ldots,z_k)\dd z
       =(\E_U W_J)\,\E H(V_1,\ldots,V_{N+k}),
\end{equation}
where the $V_i$ are independent with law $P$. The masses have law \eqref{marks} conditional on the targets. In particular, $f_U-\int f_U\dd P$ is the potential \eqref{pot} for these masses.
\end{lem}
\begin{proof}
We detail the counting lemma in~\cite[Appendix A.1]{Xu}. Almost surely every simple alternating cycle of the cost matrix has nonzero alternating sum. Conditional on the targets this follows by varying one point of the cycle, since differences of its two costs are piecewise affine with nonzero slopes. For a fixed configuration of $N+k$ points with this property, consider all choices of $N$ base points. Count the remaining points in each base cell.
To realize any vector $(a_j)$ of nonnegative integer counts with $\sum a_j=k$, give each of the $N+k$ points supply one and give target $j$ demand $a_j+(n-1)/n$. The totals agree. An optimal transport matrix exists by compactness. Linear programming duality gives variables $u_i,q_j$ with $u_i\le c_j(V_i)+q_j$ and equality on each positive entry. The bipartite graph of positive entries has no cycle, since equalities on a cycle would give a zero alternating sum. In each connected component the sum of demands equals the number of supply vertices. If there are $h$ target vertices there, this implies $h(n-1)/n$ is integral. As $1\le h\le n$, it follows that $h=n$. The graph is a tree.

There are $N+k+n-1$ edges. Subtracting one for each supply vertex leaves $n-1$, the sum of their excess degrees. Thus at most $n-1$ points split their supply. At most $a_j$ unsplit points can go to $j$, since its demand is less than $a_j+1$. At least $N+k-\sum a_j=n-1$ points must therefore split. Equality holds in both counts. Each split point has degree two and there are exactly $a_j$ unsplit points at $j$.

Contract the split points to edges between targets and remove the unsplit leaves. Orient this tree away from a chosen $j$. Assign each split point to the child endpoint of its edge. Each target other than $j$ receives one point. Dual feasibility lower bounds the cost of every assignment of the split points to those targets by the right side below, and our assignment attains it. Thus with the split points as base,
\[
 D_j=\sum_{\text{split }i}u_i-\sum_{\ell\ne j}q_\ell .
\]
It follows that $D_j-q_j$ does not depend on $j$. Each unsplit point uniquely minimizes $c_j+D_j$ at its assigned target. Any additional equality edge would close a cycle in the tree. This realizes the requested vector. The number of count vectors is $\binom{n+k-1}{k}$ by stars and bars, equal to the number of possible base subsets. Since a subset gives a single vector almost surely, each occurs exactly once.

Conditional on the unordered enlarged sample, the label set of the base is uniform among these subsets. After choosing the unique subset giving the required counts, exactly $\prod_j a_j!$ out of $k!$ orderings give the prescribed ordered list. In particular, for the event $A_J$ that the extra points land in those cells,
\[
 \PP(A_J\mid\text{unordered sample})
   =\binom{N+k}{k}^{-1}\frac{\prod_j a_j!}{k!}.
\]
The right side is deterministic. Since $H$ is symmetric, $\E[H\one_{A_J}]=\E H\,\PP(A_J)$. Multiplying by $n^k$ converts each extra integration from $P$ to volume, giving \eqref{tilt}. With $H=1$ we get
\[
 \E_U\prod_j(m_j/n)^{a_j}=(n-1)!\prod_j a_j!/(n+k-1)!.
\]
To identify these moments, write independent unit exponentials as $\omega_i=t p_i$ with $t=\sum_i\omega_i$, $\sum_i p_i=1$. The Jacobian is $t^{n-1}$ in $t,p_1,\ldots,p_{n-1}$. The joint density factors into a gamma density in $t$ and the constant $(n-1)!$ on the simplex in the other variables. Thus $\E\prod p_j^{a_j}=\prod_j a_j!/\E t^k$ by independence, and $\E t^k=(n+k-1)!/(n-1)!$. This gives exactly the displayed moments. Polynomials are dense in continuous functions on the compact simplex, so the moments determine the law. The minimizing rule has precisely these cell volumes, so duality proves the last assertion.
\end{proof}

\subsection{What the insertion formula gives for a single edge}
Let $\pi$ be the optimal permutation plan on the enlarged sample for $k=1$. Write $T_U$ for the rule with cells $B_j$. For fixed targets and bounded measurable $g$ we have
\begin{equation}\label{oneedge}
 \E\int g\,\dd\pi=n\E g(V_n,T_U(V_n))
    =\E_U\int_Q g(x,T_U(x))\,\dd x .
\end{equation}
The first equality uses exchangeability and the optimal deletion formula defining $f_U$. In particular, each of the $n$ ordered source labels has the same expected contribution as the last one. The second uses independence of the last point from $U$. The allocation on the right has the law of \eqref{pot} with masses \eqref{marks}, conditional on the targets. Taking $g$ equal to the squared distance gives the conditional mean of $F$. A statistic involving two edges of the same permutation need not follow from this calculation. In Section~\ref{sec:transfer} we use the full identity \eqref{tilt} to retain the dependence on $U$.

For the original $F$, differentiation in a site $x_i$ gives
\begin{equation}\label{gradient}
 \nabla_i F=2\int(x_i-y)\,\pi_i(\dd y),\qquad
 \mathcal E(F):=\sum_i\E|\nabla_i F|^2\le 4b\,\E F,
\end{equation}
where $\pi_i$ has mass one and the sum runs over all random coordinates. For a permutation this follows by uniqueness off a null set. For a cell, using the current plan as a competitor gives the upper directional derivative, and the opposite direction gives equality at differentiability points. The cost is Lipschitz for fixed $n$, and cut loci are null for the volume integral.
More explicitly, \eqref{site} applies after replacing the prefactor $q$ of the probability cost by $n$ and using the distance on $Q$. Jensen's inequality bounds each squared gradient by $4\int|x_i-y|^2\pi_i(\dd y)$. Summing once for each random marginal proves the energy bound.

\section{Moment bounds and the spatial Taylor remainder}\label{sec:moments}
We need moments of the displacement of the \emph{quadratic} optimizer. A bound on the minimum for a different power would give the wrong direction of comparison. The input below is the deterministic large-scale linearization theorem of Goldman, Huesmann and Otto~\cite{GHO}. We give the details of its use with random masses and with reflection. For related results see~\cite{GH,DMT,GKT}.

\begin{lem}\label{mom}
Let $T$ use independent uniform sites with unit or Dirichlet masses. For each finite $p\ge1$, the shortest displacement satisfies
\[
 \sup_{z\in Q}\E |T(z)-z|^p\le C_p \ell^{C_p},\qquad
 \ell=\begin{cases}1+\log L&d=2,\\1&d\ge3.\end{cases}
\]
Here the supremum may be taken in the essential sense. The factor $\ell^{C_p}$ is a convenient allowance for logarithmic losses in dimension two. The same bound holds for the average $n^{-1}\E\int |x-y|^p\dd\pi$ over a plan in either original model and for the marked allocation, in either orientation.
\end{lem}
\begin{proof}
We first establish estimates at a fixed location, uniformly in that location. The last step integrates the bound.
\paragraph{Counting with copies and marks.}
We work on the periodic extension and use coordinates centered at a fixed $z$. Let $\eta$ also denote the extended point measure. In a ball of radius at most $C L$, each site has at most $C_d(C)$ copies. For measurable $A$ in this ball with $v=|A|\ge c>0$,
\begin{equation}\label{count}
 \|\eta(A)-v\|_{p}\le C_{p,c,C}\sqrt v .
\end{equation}
For the unnormalized measure, group all copies of the same parent site into a single random variable. The $n$ variables are independent, even in the reflected model. Their means sum to $v$ by tiling. For every integer $h\ge1$ the sum of their $h$th absolute moments is at most $C_h v$, since the number of copies per parent is bounded and the marks have all moments. Centering preserves this estimate up to a factor $2^h$. In the expansion of the $2k$th centered moment only terms in which each label appears at least twice survive. Grouping by the number of distinct labels gives $C_k\sum_{j=1}^k v^j\le C_{k,c}v^k$. This proves \eqref{count} for the unnormalized measure, by choosing $2k\ge p$.

For normalized marks let $\bar\omega=n^{-1}\sum_i\omega_i$ and denote the unnormalized mass by $M'$. On $\bar\omega\ge1/2$ use
\[
 |M'/\bar\omega-v|\le2|M'-v|+2v|\bar\omega-1|.
\]
The second term has norm at most $C_p v/\sqrt n\le C_p\sqrt v$. The exponential Laplace transform gives $\PP(\bar\omega<1/2)\le(e^{1/2}/2)^n$. On this event the normalized mass is at most $Cn$. This proves \eqref{count}. The same proof for a bounded deterministic test supported in $A$ gives the centered bound multiplied by its supremum norm, with centering at its volume integral.

\paragraph{Transport within balls and cubes.}
For a ball or cube $B$ of scale $1\le r\le C L$, let
\[
 D(B)=|B|^{-1}W_2^2(\eta|_B,(\eta(B)/|B|)\,dx|_B).
\]
We use the cost with unnormalized equal finite masses, with Euclidean distance on this ball or cube in the lift. We claim
\begin{equation}\label{cellcost}
 \|D(B)\|_p\le C_p\ell^2.
\end{equation}
Subdivide a cube dyadically down to scale between one and two. For a ball use the images of these subdivisions under a fixed scaled bi-Lipschitz map from a cube to a ball, for example $u\mapsto u\|u\|_\infty/|u|$ on the centered unit cube of side two, extended by zero at zero. Thus volumes are comparable to scale to the power $d$ and the Poincar\'e constants in the squared inequality are $O(s^2)$ on cells of scale $s$.

Join the uniform histogram on a parent of mass $M_0$ to its child histogram of masses $M_i$ and volume fractions $p_i$. The cost is at most
\begin{equation}\label{hist}
 C s^2 \sum_i(M_i-p_i M_0)^2/M_0
\end{equation}
with value zero if $M_0=0$. To verify this, write $U$ for the parent and $g$ for the child density minus the parent density. Its integral vanishes. The mean-zero weak Neumann solution of $-\Delta u=g$ satisfies
\[
 \|\nabla u\|_2^2=\int_U gu\le Cs\|g\|_2\|\nabla u\|_2,\qquad
 \|g\|_2^2=\sum_i\frac{(M_i-p_iM_0)^2}{p_i|U|}.
\]
Norms here use volume. The $p_i$ are bounded below. The same interpolation as in \eqref{action}, with initial density $M_0/|U|$ and flux $a'(t)\nabla u$, costs at most $4|U|\|\nabla u\|_2^2/M_0$. The weak Neumann identity makes zero extension admissible. This proves \eqref{hist} also for these Lipschitz cells.

On $M_0\ge |U|/2$, each difference in \eqref{hist} has $L^{2p}$ norm at most $C_p|U|^{1/2}$ by \eqref{count}. On the complementary event the sum of ratios is at most $C M_0$, and the probability is at most $C_p |U|^{-p}$ by \eqref{count} at exponent $2p$. Thus the $L^p$ norm of the cost of one parent is at most $C_p s^2$. There are at most $C|B|s^{-d}$ parents at that scale. The finest histogram costs at most $C\eta(B)$ to join to the atoms, by the diameter bound in each cell. Applying the transport triangle inequality, then Minkowski in $L^{2p}$, gives
\[
 \|D(B)^{1/2}\|_{2p}\le C_p\left(1+\sum_s s^{1-d/2}\right)\le C_p\ell .
\]
The dyadic sum is logarithmic only in dimension two. This proves \eqref{cellcost}. It also bounds the energy per unit volume on $Q$, since the cube plan is admissible on the torus.

\paragraph{The deterministic linearization theorem.}
Here are the precise consequences of~\cite[Theorem 1.2 and Remark 1.3]{GHO} we use. Orient the lifted plan $\gamma$ from the atoms to volume and denote its coordinates by $(a,w)$. Fix a smooth nonnegative radial unit-integral function $\rho$ supported in the unit ball, positive near zero, and write $\rho_s=s^{-d}\rho(\cdot/s)$. Take $1\ll t\ll L$. Suppose that
\begin{align}
 |B_L|^{-1}\int_{\{a\in B_L\text{ or } w\in B_L\}} |a-w|^2\dd\gamma
 &\le t^2(L/t)^{1/2},\nonumber\\
 D(B_s)&\le t^2(s/t)^{1/2}\quad(t\le s\le L)
 \label{ghohyp}
\end{align}
on a geometric sequence of radii in the second line. The cited theorem, rescaled by $t$ with rate $\beta(r)=r^{1/2}$, gives a single distributional solution $\Delta u=\eta-1$ in a ball of radius comparable to $L$. For $C_0t\le s\le c_0L$, put $h_s=\int\rho_s\nabla u$. Then
\begin{align}
 \left|\int \rho_s(a)(w-a-h_s)\dd\gamma\right|
       &\le C t^2(s/t)^{1/2}/s,\label{gho1}\\
 |w-a-h_s|&\le Cs\quad\text{on }\operatorname{supp}\gamma
                      \text{ with }w\in B_s(h_s).\label{gho2}
\end{align}
The rate is increasing, is one at one, and satisfies the required summability since $\beta(r)/r=r^{-1/2}$. The second bound is a weakening of their (1.12). The first marginal on $B_L$ is $\eta$ restricted to $B_L$, and the second there is volume. Cyclic monotonicity holds by the extension after \eqref{marks}.
In this application the rescaling sends $(a,w)$ to $(a/t,w/t)$ and multiplies transported mass by $t^{-d}$, preserving the volume marginal. Thus both hypotheses divide by $t^2$, and the error in the averaged displacement after scaling back is $t\beta(s/t)/(s/t)$. The second estimate uses $(\beta(s/t)/(s/t)^2)^{1/(d+2)}\le1$. The local hypotheses in the paragraph preceding equation (1.4) of~\cite{GHO} suffice. In particular no total-mass constraint is imposed on $\eta(B_L)$, since the comparison in $D(B_s)$ uses the local mean density.

\paragraph{From a shift to an absolute displacement.}
By \eqref{cellcost} and a geometric sum, the probability that \eqref{ghohyp} fails is at most $C_p\ell^{2p}t^{-2p}$ for every $p$. For the first line, the integral is bounded by a constant times the full energy on $Q$ by periodicity, separately in each marginal. We may take $t$ dyadic and use radii descending from $L$ to $t$ with successive ratios between two and four, merging the last two steps if necessary, as in the cited remark.
Indeed the failure probabilities for the second line at the chosen radii sum to at most $C_p\ell^{2p}t^{-2p}\sum_s(t/s)^{p/2}$. The sum is bounded uniformly. Requiring the original energy per volume to be at most $t^2$ has the same probability cost.

For clarity we bound the shift, which is essential when using \eqref{gho2} at the origin. Choose a deterministic $s_0=c_0 L$ with $c_0$ small enough. At this scale $\int \rho_{s_0}\dd\eta\ge1/2$ except on an event of probability at most $C_p L^{-p}$ for every fixed $p$, by \eqref{count}. Cauchy--Schwarz in \eqref{gho1} bounds $|h_{s_0}|$ by $Ct$ on the good event where also the original energy per volume is at most $t^2$. In detail, with $m_0=\int\rho_{s_0}\dd\eta$,
\[
 m_0 |h_{s_0}|
 \le \sqrt{m_0}\left(\int\rho_{s_0}(a)|w-a|^2\dd\gamma\right)^{1/2}
       +Ct(t/s_0)^{1/2}
 \le Ct(\sqrt{m_0}+1).
\]

For $s$ between $C_0t$ and $s_0/2$ with a dyadic step, let $\Delta v_s=\rho_s-\rho_{2s}$ on $\R^d$. There is a smooth radial solution supported in $B_{2s}$ since the right side has zero integral, and $|\nabla v_s|\le Cs^{1-d}$ by scaling. Thus
\[
 h_s-h_{2s}=-\int\nabla v_s\dd(\eta-dx).
\]
For example, the radial derivative is $r^{1-d}\int_0^r u^{d-1}(\rho_s(u)-\rho_{2s}(u))\dd u$, which vanishes outside $2s$. The additive constant makes $v_s$ zero there. The displayed identity follows by moving $\Delta$ from $v_s$ to $\nabla u$ and then moving the gradient to $v_s$. Compact support eliminates boundary terms. Although the solution in the cited theorem was chosen on a good event, the integral on the right is defined for every realization. Its $L^p$ norm is at most $C_p s^{1-d/2}$ by \eqref{count}. The sum of absolute values of these dyadic differences has norm at most $C_p\ell$.

Consequently, outside an event of probability at most $C_p\ell^{2p}t^{-p}$, all dyadic shifts down from $s_0$ to $C_0t$ have size at most $C_1t$. Choose $A>\max(C_0,2C_1)$ and a dyadic scale $s\in[At,2At]$. Then $0\in B_s(h_s)$, so \eqref{gho2} gives $|a|\le Cs+C_1t$ at $w=0$. If $2At>s_0$, the diameter bound already gives $|a|\le Ct$. Translating back proves the tail estimate at any deterministic location where the allocation is defined. To get a moment of order $h$ choose $p>h$ and sum the bound times $2^{jh}$ at $t=2^j$. The geometric series converges. For the integrated statement apply Fubini and, for permutations, \eqref{oneedge} with the displacement power. Reversing an edge preserves its length.
\end{proof}

\subsection{A sum over eigenfunctions}
Use real eigenfunctions $e$ orthonormal for $P$, always excluding the constant. Take products of cosines on the cube, and real sines and cosines of linear phases on the torus. Write $\la_e=\Lambda_j/L^2$ for the corresponding eigenvalue. In particular $\|e\|_\infty\le C$, $\|\nabla e\|_\infty\le C\sqrt{\la_e}$. Put
\[
 I_a=\{e:0<\sqrt{\la_e}\le a\},\qquad
 S_a=\sum_{e\in I_a}\la_e^{-2},\qquad J_a=\sum_{e\in I_a}\la_e^{-1}.
\]
For a plan $\gamma$ used below, let $v=y-x$ in shortest lifts. Define its symmetric matrix measure $S(\gamma)$ and the normalized remainder $R_e(\gamma)$ by
\begin{align}
 S(\gamma)&=\int\!\int_0^1 (1-t)v\otimes v\,\delta_{x+tv}\dd t\,\gamma(\dd x,\dd y),\label{stress}\\
 R_e(\gamma)&=\frac{1}{\sqrt n\,\la_e}
 \int\bigl(e(y)-e(x)-\nabla e(x)\cdot v\bigr)\dd\gamma
 =\frac{1}{\sqrt n}\int\frac{\nabla^2e}{\la_e}:dS(\gamma).
 \label{rem}
\end{align}
Here $A:B=\sum_{i,j} A_{ij}B_{ij}$. Formula \eqref{rem} is Taylor's theorem with the integral remainder along $x+tv$. All the measures in \eqref{stress} use the full mass $n$ of the plan. On the torus line segments are projected back to the torus after choosing the shortest lift. For periodic integrals of plans we take the first endpoint over one period and the second in the corresponding lift. In a convolution we use all periodic copies, equivalently the periodized kernel on one period.

\begin{lem}\label{stressbound}
For the plans of Lemma~\ref{mom}, including either orientation, one has
\begin{equation}\label{Rest}
 \sum_{e\in I_1}\E|R_e(\gamma)|^2\le C n\ell^C .
\end{equation}
More generally, for $A\ge1$ and a scalar $c$, if $\rho$ is chosen with $|\wh\rho|\ge1/2$ on the unit frequency ball, then
\begin{equation}\label{lowstress}
 \sum_{e\in I_{1/A}}|R_e(\gamma)|^2
 \le C\int_{Q^*}|\rho_A*S(\gamma)^*-c\,\mathrm{Id}|^2\dd x .
\end{equation}
Here $Q^*$ is one period of the extension and a star extends the entire plan by translations or reflections, with the vectors reflected as well. For a permutation on the cube we reflect entire edges, regardless of whether the extended plan is optimal. Only the allocations in the proof of Lemma~\ref{mom} require a cyclically monotone lift.
\end{lem}
\begin{proof}
Use the Fourier convention $\wh\rho(\xi)=\int e^{-\mathrm i\xi\cdot x}\rho(x)\dd x$. Since $\rho$ is even, nonnegative, supported in the unit ball and has mass one, $\wh\rho(\xi)\ge\cos(1)>1/2$ on $|\xi|\le1$. On $Q^*$ each entry of $\nabla^2 e/\la_e$ is a sum of boundedly many exponentials of frequency length $\sqrt{\la_e}$, with uniformly bounded coefficients and overlap. Its contraction against the extended measure is the original integral multiplied by $|Q^*|/n$, by reflection of both tensors. Convolution multiplies each frequency by $\wh\rho(A\xi)$, and constants have zero pairing. Bessel's inequality gives \eqref{lowstress}.
In detail put $m_*=|Q^*|/n$ and $U=\rho_A*S(\gamma)^*-c\,\mathrm{Id}$. For $\sqrt{\lambda_e}\le1/A$, radiality makes the multiplier common to all frequencies of $e$. Therefore
\[
 \int_{Q^*}\frac{\nabla^2e}{\lambda_e}:U\,\dd x
 =m_*\sqrt n\,\wh\rho(A\sqrt{\lambda_e}) R_e(\gamma),
\]
where the radial transform is written as a function of length. In the Fourier expansion each unnormalized exponential paired with $U$ costs a factor $|Q^*|^{1/2}$ relative to an orthonormal one. Its square divided by $m_*^2 n$ is $1/m_*$. Each frequency is used only a bounded number of times, proving \eqref{lowstress}.

For $A=1$, write $w(z,x)=(1+\operatorname{dist}_{Q^*}(z,x))^{-p}$ with $p>d$. If the smoothing kernel at $z$ sees a segment, its initial point is at periodic distance at most $1+|v|$ from $z$, so $1\le Cw(z,x)(1+|v|)^p$ on such a segment. The absolute value of the smoothed tensor at $z$ is at most $C\int w(z,x)(1+|v|)^{p+2}\dd\gamma^*$. By Cauchy--Schwarz, its square is at most
\[
 C\int (1+|v|)^{2p+4} w(z,x)
 \left(\int w(z,x')\dd\gamma^*(x',y')\right)\dd\gamma^*(x,y).
\]
After integrating $z$, the product of weights costs at most $Cw(x,x')$ by splitting at half the distance between $x$ and $x'$. The inner weighted mass at $x$ has bounded moments of every fixed order under the averaged first marginal divided by $|Q^*|$. For volume this is deterministic. For a point marginal, condition on the parent of the chosen point. Its own copies contribute at most $C$ before marking, and the other independent parent contributions have bounded sum of moments of each integer order by integrability of $w$. Normalized marks have uniformly bounded joint moments of each fixed degree by \eqref{marks}, also with the one extra mass factor from the first marginal. Expanding integer powers gives the assertion. A final Cauchy--Schwarz inequality under the averaged plan and Lemma~\ref{mom} prove \eqref{Rest}.
More explicitly, let $M_w(x)=\int w(x,x')\dd\gamma^*(x',y')$, taking the first coordinates over one period. The preceding calculation bounds the expected integral of the squared smoothed tensor by
\[
 C\left(\E\int(1+|v|)^{4p+8}\dd\gamma^*\right)^{1/2}
  \left(\E\int M_w(x)^2\dd\gamma^*\right)^{1/2}.
\]
The factors are at most $C\sqrt n\,\ell^C$ and $C\sqrt n$ respectively. This explains why integrated displacement moments suffice even though the endpoints and displacements are dependent.
\end{proof}

\section{The quadratic approximation and the transition at dimension four}\label{sec:low}

On $Q$ we use \eqref{forms} for the periodic or Neumann Laplacian. Indeed Parseval applied to the periodic Fourier series gives the identities, using even reflection in each coordinate for the Neumann form. Set $n_c=n$, write $\xi_i$ for all the sites in the original samples, and let
\[
 w_i=\epsilon_{c(i)}/\sqrt n,\qquad Z_e=Z_e(w)=\sum_c\epsilon_c Z_{c,e}.
\]
These weights give $\E Z_e^2=b$.
Using \eqref{gradient} with $\pi_c$ oriented from sample $c$, Taylor's formula gives the exact response
\begin{equation}\label{response}
 D_{c,e}F=2\epsilon_c Z_e/\la_e+2 R_e(\pi_c).
\end{equation}
Indeed $-\nabla e(x)\cdot v=e(x)-e(y)+[e(y)-e(x)-\nabla e(x)\cdot v]$. In model 1 the integral of $e$ against volume vanishes.

\subsection{Bounds on the orders of the expansion}
Consider the centered quadratic statistic
\begin{equation}\label{H}
 H=\frac1n\sum_{i\ne j}\epsilon_{c(i)}\epsilon_{c(j)}K(\xi_i,\xi_j),
 \qquad K(x,y)=\sum_{e\in I_1}\frac{e(x)e(y)}{\la_e}.
\end{equation}
We omit the diagonal also on the cube, where $K(x,x)$ varies with $x$. Orthogonality gives
\begin{align}
 \Var H&=2b(b-1/n) S_1,\label{varH}\\
 A_{c,e}H&=2\epsilon_c (Z_e-\epsilon_c Z_{c,e}/n)/\la_e,\qquad e\in I_1. \label{AH}
\end{align}
In \eqref{AH} integrating an argument leaves $n-1$ choices for the missing index if the surviving argument has the same color, and $n$ otherwise.
These are \eqref{varw} and \eqref{contractw}, since $\sum_iw_i^2=b$ and $\sum_i w_i^4=b/n$. We will also use the following elementary frequency counts. On each dyadic annulus $s/2<\sqrt{\lambda_e}\le s$ the number of modes is at most $C(Ls)^d$, and the annulus is empty if $s<c/L$. Thus the respective contributions to $J_a$ and $S_a$ are at most $Cn s^{d-2}$ and $Cn s^{d-4}$. Summing downwards from $a\le1$ gives
\begin{align}\label{lattice}
 J_a&\le Cn\begin{cases}\ell&d=2,\\a^{d-2}&d>2,\end{cases}
 & S_a&\le C\begin{cases}L^4&d<4,\\n(1+\log L)&d=4,\\n a^{d-4}&d>4.\end{cases}
\end{align}
A zero exponent gives one contribution per scale. For a negative exponent the smallest nonempty scale dominates. In particular $J_1$ grows at most logarithmically after division by $n$.

\begin{prop}\label{bound}
For all $d\ge2$ we have
\begin{equation}\label{lowapprox}
 \E|F^\circ-H|^2\le C n\ell^C .
\end{equation}
In $d\ge5$, $\Var F\le C n$ and
\begin{equation}\label{order}
 \lim_{M_0\to\infty}\limsup_{n\to\infty}
  n^{-1}\sum_{m>M_0}\|P_m F\|_2^2=0 .
\end{equation}
\end{prop}
\begin{proof}
Apply \eqref{comp} with $D=1$, $V=F$, $n\ge4$ and $\lambda_*\ge cL^{-2}$. Put $G=F^\circ-H$. Subtracting \eqref{AH} from \eqref{response} gives
\[
 A_{c,e}G=2 R_e(\pi_c)-B_{c,e}F+2 Z_{c,e}/(n\la_e)
 \quad(e\in I_1).
\]
The summed squared norms $\|\cdot\|_-^2$ of these three terms are bounded by $C n\ell^C$ by \eqref{Rest}, $CJ_1\mathcal E(F)/n$ by \eqref{Best}, and $C S_1/n^2$ by $\E Z_{c,e}^2=1$, respectively. Here $\mathcal E(F)\le C n\ell^C$ by \eqref{gradient} and Lemma~\ref{mom}. Substituting \eqref{lattice} and using $L^2/n\le1$ proves \eqref{lowapprox}. Enlarge the constant to cover $n<4$. For $d>4$, $\Var H\le Cn$ by \eqref{varH}, proving the variance bound by the triangle inequality in $L^2$.

For the tail \eqref{order}, fix $0<a<1$ and $M_0\ge2$. Apply the counting argument of Proposition~\ref{compare} to $F$ at orders $M_0<m\le n/2$ only. With $\sqrt{\lambda_e}>a$ we use $1/m\le1/M_0$ in \eqref{parsed}, then \eqref{parseg}, at cost $\mathcal E(F)/(M_0 a^2)$. For $e\in I_a$ the bound from \eqref{Aexact} is
\[
 2\sum_c\sum_{e\in I_a}\sum_{M_0<m\le n/2}
        \frac{\|P_{m-1}(D_{c,e}F-B_{c,e}F)\|_2^2}{m},
\]
where the outer sum runs over all colors and the indicated modes. For the derivative term discard the projections by orthogonality after bounding $1/m$ by $1/M_0$. By \eqref{response}, \eqref{Rest} and \eqref{lattice} this costs $C(S_1+n)/M_0\le Cn/M_0$. For the order-preserving term keep $1/m$, since \eqref{Best} uses precisely this weight. The cost is at most $CJ_a\mathcal E(F)/n\le Cna^{d-2}$. The orders above $n/2$ contribute $O(L^2)$ as in \eqref{comp}. Divide by $n$ and let $n\to\infty$. The upper limit is at most $C[(M_0a^2)^{-1}+a^{d-2}]$. Now send $M_0$ to infinity first, then $a$ to zero.
\end{proof}

\subsection{The limiting laws in dimensions two and three}
In dimensions two and three, $n\ell^C=o(L^4)$. For any fixed finite initial set of modes, $H/L^2$ restricted to those modes has limit $b\sum_j(G_j^2-1)/\Lambda_j$ with the same restriction. Indeed, for each $e$ the numerator is $Z_e^2-n^{-1}\sum_i e(\xi_i)^2$, and the joint central limit theorem and law of large numbers apply. The variance of the omitted part divided by $L^4$ is bounded by $2b^2\sum_{j>J}\Lambda_j^{-2}$ after retaining the first $J$ modes. This tends to zero. Equations \eqref{norm}, \eqref{varH} and \eqref{lowapprox} prove \eqref{low} with second moments.
The corresponding modes on the unit domain are fixed as $n$ varies since only the arguments are rescaled. The $b$ independent samples give a limiting covariance $b\,\mathrm{Id}$ for the vector of $Z_e$ and a diagonal limit $b$ for each mode. In these dimensions the summability of $\sum_j\Lambda_j^{-2}$ follows by the same annulus count at unit scale. The variance in \eqref{varH} divided by $L^4$ thus converges to $2b^2\sum_j\Lambda_j^{-2}$. Non-Gaussianity follows from the positive third cumulant, by the calculation in Corollary~\ref{square}.

\subsection{The Gaussian limit in dimension four}
In dimension four,
\begin{equation}\label{weyl}
 S_1=L^4\left(\frac{\log L}{8\pi^2}+O(1)\right)
     =\frac{n\log n}{32\pi^2}+O(n).
\end{equation}
Indeed the number of unit-domain frequencies of length at most $s$ is $|B_1^4|s^4/(2\pi)^4+O(1+s^3)$ by covering the lattice points with unit cubes. For Neumann frequencies the positive orthant fraction cancels the change of spacing, and coordinate planes contribute only to the error. Partial summation gives \eqref{weyl}.
In detail the leading coefficient of the counting function $N(s)$ is $(\pi^2/2)/(2\pi)^4=1/(32\pi^2)$. The sum divided by $L^4$ is
\[
 \int_{(0,L]}s^{-4}\dd N(s)
 = L^{-4}N(L)+4\int_0^L s^{-5}N(s)\dd s .
\]
The count vanishes near zero. Above one the error integrates to $O(1)$, and the coefficient of $\log L$ is $4/(32\pi^2)$.

We verify the Gaussian limit of \eqref{H} directly. List $N'=bn$ independent positions in any fixed order, with signs $\tau_i=\epsilon_{c(i)}$, and expose them successively. The differences
\[
 \Delta_j=\frac{2\tau_j}{n}\sum_{i<j}\tau_i K(\xi_i,\xi_j)
\]
are martingale differences with sum $H$. Set $K_2(x,y)=\int K(x,z)K(y,z)\dd P(z)$, whose eigenvalues on the selected modes are $\la_e^{-2}$. The sum of conditional variances is
\[
 \frac4{n^2}\sum_{i,l=1}^{N'}(N'-\max(i,l))\tau_i\tau_l K_2(\xi_i,\xi_l).
\]
Indeed the conditional expectation of each difference is zero by integrating $\xi_j$. In its conditional second moment a pair $i,l$ is available exactly when $j>\max(i,l)$, giving the multiplicity shown. Only $i=l$ contributes to the mean, which is $4\binom{N'}2S_1/n^2=\Var H$.

The diagonal variance is at most $CS_1^2/n$ since the terms are independent with coefficients $O(1/n)$ and $K_2(x,x)\le CS_1$. In the off-diagonal variance only equal or reversed pairs survive, as in \eqref{varw}. There are $O(n^2)$ such pairs, with coefficient products $O(n^{-2})$, and
\[
 \E K_2(\xi_1,\xi_2)^2=\sum_{e\in I_1}\lambda_e^{-4}
       \le L^8\sum_j\Lambda_j^{-4}=O(L^8).
\]
Both variance bounds are $o(S_1^2)$ by \eqref{weyl}. The conditional variance sum divided by $\Var H$ therefore tends to one in $L^2$.

For the fourth moments condition instead on $\xi_j$. The summands over $i<j$ before the common factor are independent and centered. Their conditional second moments are at most $C S_1$ and the fourth moments are at most $C\|K\|_\infty^2S_1$. Expanding the fourth power leaves $j-1$ single-index terms and $6\binom{j-1}2$ paired terms. Summing gives
\[
 \sum_j\E \Delta_j^4\le C\left(\frac{S_1^2}{n}
       +\frac{\|K\|_\infty^2 S_1}{n^2}\right)=o(S_1^2),
\]
since $\|K\|_\infty\le CJ_1=O(n)$. For any fixed $\delta>0$, the expected conditional Lindeberg sum for the normalized differences is bounded by $\sum_j\E \Delta_j^4/(\delta^2(\Var H)^2)$, which tends to zero. The martingale central limit theorem~\cite[Chapter~3]{HH} gives $H/\sqrt{\Var H}\law N(0,1)$. Finally,
\[
 \frac{n}{\sqrt{\log n}} C_{n,b}^\circ
  =\frac{F^\circ}{\sqrt{n\log n}},\qquad
 \frac{\Var H}{n\log n}\longrightarrow\frac{b^2}{16\pi^2}.
\]
The squared error \eqref{lowapprox} divided by $n\log n$ tends to zero, proving \eqref{crit} and convergence of its second moment.

\section{Stationary limits of the allocations in high dimension}\label{sec:alloc}
In Sections~\ref{sec:alloc}--\ref{sec:clt} we assume $d\ge5$. For background on stationary optimal transport see Huesmann and Sturm~\cite{HS} and Huesmann~\cite{H}. Goldman, Grotto and Trevisan~\cite[Appendix A.5]{GGT} study local limits of marked allocations, including on flat tori, see in particular their Proposition A.5.2. We need local approximation of the potential itself with its finite-volume normalization. In this section the sites are independent uniform points, and their masses are either one or given by \eqref{marks}. We prove uniqueness of the limiting allocation using a square-integrable potential, then control the low frequencies of the potential.

\subsection{Tightness and uniqueness}
Let $O$ be an independent uniform point of $Q$. Local observations are expressed relative to $O$, using the shortest representative for torus differences. On the cube we may extend by reflection whenever a field outside the cube is needed. We say a sequence is approximable by \emph{local functions of the marked sites} if for every tolerance its limiting upper mean square error can be made smaller than that tolerance by a bounded function of the marked sites in a fixed ball about $O$, expressed in relative positions. We may take functions continuous outside a null set of the limiting marked Poisson law. The same approximation must work on both domains.

\begin{prop}\label{localloc}
At the uniform origin, the marked sites and the allocation have a common local limit on the two domains. The input is a Poisson process of intensity one with unit marks or independent mean-one exponential marks. The limiting allocation is a measurable, translation-equivariant function of this input, up to null sets. On bounded sets in local coordinates, the displacement field can be approximated in mean square by local functions of the marked sites, with the approximation also allowed to depend on the spatial argument. The centered scalar $\phi(O)$ is approximable by local functions of the marked sites.
\end{prop}
\begin{proof}
Write $\gamma=(\mathrm{id},T)_\# dx$, and $\langle f,g\rangle_P=\int fg\dd P$. By integration by parts and \eqref{rem},
\begin{equation}\label{phifourier}
 \langle\phi,e\rangle_P
  =-\frac{2}{\sqrt n\,\la_e} M_e+\frac{2}{\sqrt n}R_e(\gamma),
 \qquad M_e=\frac1{\sqrt n}\sum_j m_j e(y_j).
\end{equation}
To check the signs, multiply the weak eigenfunction equation by $\phi$ and use $\nabla\phi=-2(T-x)$. In the integrated Taylor formula for $e(T)-e(x)$ the left side is $\sqrt n\,M_e$, and the remainder is $\sqrt n\,\lambda_e R_e$. Dividing the resulting gradient identity by $n\lambda_e$ gives \eqref{phifourier}.
Here $\E M_e^2=\E m_1^2\le2$. Thus \eqref{Rest} and $S_1\le Cn$ bound the expected sum of squared coefficients through frequency one. Above one the sum is at most $\int|\nabla\phi|^2\dd P$, with bounded expectation by Lemma~\ref{mom}. Since the zero mode is absent, this proves
\begin{equation}\label{uniformphi}
 \E|\phi(O)|^2\le C.
\end{equation}
\paragraph{Passage to the limit.}
View the fields from a uniform origin in $Q^*$, the full period of the extension. This gives the same law for the translated fields as viewing from $O$, by reflection symmetry in distribution. Fixed windows intersect the boundary of an original copy with probability $o(1)$. In such windows the unmarked binomial process tends to a Poisson process by its multinomial count probabilities. The marked statement follows from the law of large numbers for $\bar\omega$ in \eqref{marks}. All local counts and sums of fixed powers of marks have uniformly bounded moments of each fixed order.
The symmetry assertion concerns the whole random field. Reflecting the original configuration across a midplane of the cube preserves its law. After periodic extension, this reflection of the original data has the effect of translating the extension by $L$ in the corresponding direction. Mixing over the $2^d$ choices gives a uniform origin in the period. In particular the translated joint law is stationary, meaning invariant under simultaneous translations of the input and fields.

The translated potentials are tight for locally uniform convergence. Indeed, for each fixed ball, the expected integral of $|\nabla\phi|^p$ is bounded for every $p>d$ by Lemma~\ref{mom}. Morrey's inequality controls the oscillation and \eqref{uniformphi} controls the value at zero. Take a joint subsequential limit of the marked configurations and the potentials, realized with almost sure convergence on compact sets by the Skorokhod representation theorem. One may use the local configuration topology that matches sites and their marks on balls with no boundary sites. For clarity, this convergence can also be obtained by recording finite lists on successive bounded annuli and using the absence of limiting collisions. Write $\Phi$ for the limiting potential. The functions $|x|^2-\phi(O+x)$ are convex. At every differentiability point of the limit where the sequence is differentiable, the gradients converge, by bounding each directional derivative between the two difference quotients. Consequently the translated allocations converge almost everywhere to
\[
 T_\infty(x)=x-\tfrac12\nabla\Phi(x).
\]
The joint law is stationary, and the allocation has finite moments of displacement per unit volume by Fatou's lemma.
In the representation, the exceptional sets for differentiability have a countable union of volume zero. For a unit coordinate vector $u$ and a convex function $g$, the bounds used above are
\[
 \frac{g(x)-g(x-hu)}h\le\partial_u g(x)\le
 \frac{g(x+hu)-g(x)}h .
\]
One first lets the subsequence converge for fixed $h>0$, then sends $h$ to zero. These bounds identify the limit of the gradients without requiring their uniform convergence.

Let $\eta_\infty$ denote the limiting weighted process. For each nonnegative compactly supported continuous $g$, Fatou's lemma and the exact finite-volume marginals give
\[
 \int_{\R^d}g(T_\infty(x))\dd x\le\int g\dd\eta_\infty .
\]
Both sides have expectation $\int g\dd x$. For the left side, the distribution of $T_\infty(x)-x$ is translation invariant for almost every $x$, and one integrates first in $x$. A countable determining class yields equality of the measures almost surely. This rules out any loss of incoming mass in the limit.
In this use of Fatou we first integrate over a fixed source ball, bound by the entire target integral, then let the source radius increase. More explicitly, if $\nu$ is the common distribution of the displacement at almost every $x$, Tonelli gives
\[
 \E\int g(T_\infty(x))\dd x
   =\int\!\int g(x+v)\dd x\,\nu(\dd v)=\int g(x)\dd x.
\]
The right hand side of the inequality has this mean because the point intensity and the mean mark are both one. Thus the nonnegative difference has expectation zero. In particular the limiting map sends almost every point to a site and the incoming volume at every site equals its mark.

\paragraph{Why the allocation is determined by the sites.}
On each site $y$ put $q(y)=\sup_x(\Phi(x)-|x-y|^2)$. For almost every $x$, the supporting plane of $|x|^2-\Phi(x)$ with slope $2T_\infty(x)$ gives
\begin{equation}\label{dual}
 \Phi(x)-q(y)\le |x-y|^2,\qquad
 \Phi(x)-q(T_\infty(x))=|x-T_\infty(x)|^2 .
\end{equation}
Every site receives positive volume, so the supporting-plane equality makes $q$ finite there. The supremum over rational $x$ gives measurability by continuity of $\Phi$. Prices may have either sign. To check integrability before comparing costs, let $U_0=[0,1)^d$. For a nonnegative stationary mark $f$ on the targets the mass-transport identity is
\[
 \E\int_{[0,1)^d} f(T_\infty(x))\dd x
 =\E\sum_{y\in[0,1)^d} m_y f(y).
\]
For its proof, write the left side as the sum over $k\in\Z^d$ of the expected integral on $U_0$ with the indicator of $T_\infty(x)\in U_0+k$. Translating by $-k$ changes the source to $U_0-k$ and the target to $U_0$. Summing now gives the right side. Tonelli applies to this calculation without any integrability assumption. Apply it to $f=|q|$. By \eqref{dual},
\[
 \E\sum_{y\in U_0}m_y|q(y)|
 \le \E\int_{U_0}\left(|\Phi(x)|+|x-T_\infty(x)|^2\right)\dd x<\infty .
\]
The potential term is finite by stationarity and Fatou applied to \eqref{uniformphi}, which imply $\E\int_{U_0}|\Phi|^2\dd x\le C$. Hence the same identity applies to the signed mark $q$.

Couple two subsequential limits conditionally independently given their common marked process. The joint law is stationary because translating either conditional law gives a version of the conditional law at the translated input, for each fixed translation. Denote the two limits by $(\Phi_i,T_i,q_i)$ and their expected squared displacements integrated over $U_0$ by $c_i$, $i=1,2$. The preceding identity for the mark $q_1$ applies to both maps on this joint space. Thus
\[
 c_2\ge \E\int_{U_0}\!\big(\Phi_1(x)-q_1(T_2(x))\big)\dd x
     =\E\int_{U_0}\!\big(\Phi_1(x)-q_1(T_1(x))\big)\dd x=c_1 .
\]
Interchanging the indices gives equality. The slack is nonnegative, so it vanishes almost everywhere in $U_0$ and then in every integer translate. At a differentiability point of $\Phi_1$, equality with target $y=T_2(x)$ makes $x$ a maximum of $\Phi_1(\cdot)-|\cdot-y|^2$. Differentiating gives $y=x-\nabla\Phi_1(x)/2=T_1(x)$.

In particular two independent draws from the same conditional distribution of the map agree almost everywhere. To see why the map is determined by the input, view displacements as elements of $L^2_{\mathrm{loc}}$ with the topology of convergence on bounded balls. For each set in a countable separating basis, conditional independence gives probability $p(1-p)=0$ for the first draw to belong and the second not to belong, where $p$ is its conditional probability. Thus the conditional law is a point mass. The comparison between different subsequences identifies the same measurable function on both domains. Stationarity gives equivariance for each fixed translation almost surely. Only the allocation and the potential increments have been identified at this point.

\paragraph{Approximation in a bounded window.}
For a fixed bounded window $W$, view a displacement as a function on the product of configurations and $W$ with probability times volume measure. The joint convergence above and the moment bound with an exponent greater than two give $L^2$ convergence on this product in the coupled representation. Condition the limit first on the input in larger and larger balls and the spatial argument. The conditional expectations converge in $L^2$ since their sigma fields generate the full input and argument. In each ball, bounded continuous functions of the local configuration and the argument are dense in $L^2$ of its finite measure. We can restrict to balls whose boundaries have zero probability of a site. This proves the claimed approximation for the limit. For a fixed approximant its squared error converges along the coupled subsequence by uniform integrability. Every subsequence admits this argument with the same limit, so the approximation works for the full sequence and on both domains.

The same reasoning applies to the indicator of assignment to a specified member of a finite local list, with sites ordered by distance to the origin. Positions and the assigned target converge almost everywhere. A limiting target in the list is isolated and distinct from every other site, so its index is eventually the corresponding one in the converging lists. If it is outside the list it is eventually distinct from every member. Ordering ties and sites on a window boundary have probability zero.

\paragraph{The additive constant.}
The allocation determines increments of $\Phi$. For instance its displacement determines $\nabla\Phi$, and two functions with the same weak gradient on a connected ball differ by a constant. It remains to rule out macroscopic random shifts in $\phi$. Let $S=S(\gamma)$ and write $S_\infty$ for \eqref{stress} using the stationary limiting plan. For each fixed $A\ge1$,
\begin{equation}\label{Smconv}
 (\rho_A*S^*)(O)\ \law\ (\rho_A*S_\infty)(0)
 \quad\text{with convergence of second moments}.
\end{equation}
This holds also with the reversed plan. To justify this assertion, parametrize both orientations by the starting volume point $x$ of the forward allocation. The integrand is bounded by $C_A|T(x)-x|^2$ and is zero unless $|x-O|\le A+|T(x)-x|$, using lifts. For $|x-O|>B>2A$, Minkowski's inequality bounds the $L^2$ tail by $C_{A,p}\int_{|z|>B}(1+|z|)^{-p}\dd z$ for arbitrary $p$, by Lemma~\ref{mom} on the extension. For the limit the same estimate follows by stationarity and Fatou. On a fixed ball use almost everywhere convergence and the higher moments. This proves \eqref{Smconv}.
For the tail bound write $v=T(O+z)-(O+z)$ in the lift. If $|z|>2A$, the integrand vanishes unless $|v|\ge |z|/2$. For every $p>0$,
\[
 \big\||v|^2\one_{\{|v|\ge |z|/2\}}\big\|_2
 \le(2/|z|)^p\big(\E|v|^{4+2p}\big)^{1/2}.
\]
The bound is integrable in $z$ outside the ball once $p>d$. The same estimate with a unit cube in place of the smoothing window bounds the second moment of the variation of $S_\infty$ on that cube. These estimates justify using the smoothed field before taking any large-window limit.

The mean of $S_\infty$ is $c\,\mathrm{Id}\,dx$ for a finite $c$, by stationarity, coordinate reflections and permutations. We show
\[
 \lim_{A\to\infty}\E|(\rho_A*S_\infty)(0)-c\,\mathrm{Id}|^2=0 .
\]
First replace $S_\infty$ by $\rho_1*S_\infty$. Its value at zero is square integrable and determined by the marked Poisson input. Approximate it in $L^2$ by a bounded function of the input in a fixed ball of radius $R$, and translate the approximant to every point. Jensen and stationarity bound the $L^2$ error after averaging by the original error. For the approximant, covariances vanish at distances greater than $2R$ by independence. The double integral of the covariance against $\rho_A\otimes\rho_A$ is bounded in absolute value by $C_R A^{-d}$ for a fixed bounded approximant, by integrating the second argument over a ball of radius $2R$. Let $A$ increase first, then decrease the approximation error. To remove the extra smoothing use
\[
 |\rho_A-\rho_A*\rho_1|\le C A^{-d-1}\one_{B_{A+1}}.
\]
Covering this ball by $O(A^d)$ unit cubes and using the preceding variation estimate gives an $O(A^{-1})$ error in $L^2$. This proves the claim for either orientation.

Take $a=1/A$ in \eqref{lowstress}. Divide by $n$, take expectations, and use \eqref{Smconv} at fixed $A$ before letting $A$ increase. This gives, for both orientations,
\begin{equation}\label{stressvan}
 \lim_{a\downarrow0}\limsup_n\frac1n
       \sum_{e\in I_a}\E|R_e(\gamma)|^2=0 .
\end{equation}
The expectation over the full period in \eqref{lowstress} introduces only the fixed factor $|Q^*|/n$.

By \eqref{phifourier}, \eqref{stressvan} and $S_a/n\le C a^{d-4}$,
\begin{equation}\label{phivan}
 \lim_{a\downarrow0}\limsup_n
       \sum_{e\in I_a}\E|\langle\phi,e\rangle_P|^2=0.
\end{equation}
Indeed the sum in \eqref{phivan} is bounded by $8n^{-1}(2S_a+\sum_{e\in I_a}\E|R_e|^2)$. Since convolution with the radial kernel has eigenvalue $\wh\rho(A\sqrt{\lambda_e})$ on each mode, Parseval gives
\[
 \E|(\rho_A*\phi)(O)|^2
 \le \sum_{e\in I_a}\E|\langle\phi,e\rangle_P|^2+
       \sup_{|\xi|>a}|\wh\rho(A\xi)|^2\,\E|\phi(O)|^2 .
\]
There is no constant mode. Choose $a$ small by \eqref{phivan}, then $A$ large using Fourier decay and \eqref{uniformphi}. The double limit, first $n\to\infty$ in upper limit and then $A\to\infty$, is zero.

For fixed $A$ the difference $\phi(O)-(\rho_A*\phi)(O)$ only uses increments in a bounded ball. These converge jointly with the sites. Their limit is determined by the allocation because a continuous Sobolev function on a ball with given gradient is unique up to a constant. For measurability one can recover its mean-zero version by the weak gradient equation on the ball, then take averages over shrinking balls for point values. Morrey's inequality at $p>\max(d,2)$ gives uniform integrability of squared increments. The bounded-window approximation thus applies to this difference. Given a tolerance, fix $A$ so the omitted average is small, then take a local approximant to the difference. This proves the last assertion without assuming that an arbitrary limit of potentials has a prescribed additive constant.
\end{proof}

\section{From the allocation to fixed-order kernels}\label{sec:transfer}
The key issue is control of the kernels at large separations. We specify the norm because convergence on bounded sets alone would allow variance to escape to infinity.

\subsection{A notion of local approximation for kernels}
Choose a labeled set of $m\ge1$ variables with specified colors. Write $f_n$ for the canonical kernel $F_S$ evaluated in its $m$ arguments, choosing one as the root $x$ and denoting the others by $z=(z_1,\ldots,z_{m-1})$. For a list $z$ of length $p$ use the norm
\begin{equation}\label{bulk}
 \|h\|_{[p]}^2=\int_Q\int_{Q^p}\E|h(x,z)|^2\dd z\,P(\dd x).
\end{equation}
Here $\dd z$ is ordinary volume in all $p$ coordinates. Expectation, when needed, is over extra random variables. Write $[z-x]$ for the list of differences, taking shortest representatives on tori. A deterministic family is called local in this norm if for every $\delta>0$ there is a bounded continuous compactly supported $h$ on $(\R^d)^p$ such that
\[
 \limsup_n\|f_n(x,z)-h([z-x])\|_{[p]}<\delta
\]
on both domains with the same $h$. At $p=0$ such $h$ is a constant. For random fields with a further input of sites near $x$, use the same definition allowing bounded functions of that local configuration, continuous almost surely for its limiting law and for almost every relative argument. The position arguments must still be confined to a fixed bounded window. We specify whether marks are included. These classes are closed under approximation in the displayed sense by the triangle inequality.
For deterministic $h$ the definition says $\|h\|_{[p]}^2=n^p\|h\|_{L^2(P^{p+1})}^2$. This factor matters. For example, on the torus take $p=1$ and let $h_n$ be the indicator of $L/4<|[z-x]|<L/3$ divided by the square root of the volume of this annulus. It vanishes eventually on each fixed ball and has $\|h_n\|_{[1]}=1$ for all $n$. Even subtracting its average in $z$ leaves a positive constant squared norm, since the annulus occupies a fixed fraction strictly between zero and one. The proof below estimates the tails in the full norm.

Two closure observations will be used repeatedly. The nonroot centerings are contractions in \eqref{bulk}, since replacing volume by $P$ in one variable only changes the squared norm by a constant factor. Also a bounded almost everywhere continuous function of relative positions on a fixed window may be approximated by continuous compactly supported functions there, by ordinary $L^2$ density. Its squared error in \eqref{bulk} is bounded by the Euclidean squared error, since for each root the relative positions range over a subset of Euclidean space.
\begin{lem}\label{centering}
Centering any of the $p$ nonroot arguments preserves locality, and the change tends to zero in \eqref{bulk} on a local family. The same holds for centering the root when $p\ge1$ for deterministic local families.
\end{lem}
\begin{proof}
It suffices by contraction to check bounded kernels supported where all points are within a fixed distance of the root. Integration of one nonroot variable against $P$ gives a factor $O(n^{-1})$ and enlarges the volume of support by at most order $n$. For root centering, the other points must have bounded diameter, of volume at most $Cn$ in $Q^p$, and the root average is $O(n^{-1})$. Both changes have squared norm $O(n^{-1})$. Products of centerings follow by telescoping.
\end{proof}

We will prove the following assertion for every fixed choice of colors.
\begin{prop}\label{localkernels}
The canonical kernels $f_n$ are local in \eqref{bulk} for $p=m-1$, for both models. For $m=1$ their norm tends to zero.
\end{prop}

There are two obstructions to proving Proposition~\ref{localkernels} directly from Proposition~\ref{localloc}. One has to take projections with respect to the original independent points, and the marked target volumes in the insertion construction depend on those points. Also, in the one-sample problem a local cell determines a derivative of the cost. Passing from a derivative back to a centered cost requires a further estimate at low frequencies. We address these issues separately.

\subsection{Projection in an independent sample}
We first give a bound that keeps track of the change of measure in a projection. For $N$ independent points $U$ of law $P$ with $N=n$ or $n-1$, define the coefficient of a symmetric random variable $H$ in these points by
\[
 b_s^U[H](u_1,\ldots,u_s)=
   C_{u_1}\cdots C_{u_s}\E[H\mid U_1=u_1,\ldots,U_s=u_s],
\]
where $C_u$ subtracts the $P$-average and any other parameters are held fixed. In particular $b_0^U$ integrates out $U$. Orthogonality gives the uniform bound for fixed $s$ and all sufficiently large $n$
\begin{equation}\label{contract}
 \binom Ns n^{-s}\int_{Q^s}|b_s^U[H](u)|^2\dd u\le \E_U |H|^2.
\end{equation}
This remains valid upon integration in any passive variables, including those in \eqref{bulk}.
Indeed $\binom Ns$ label sets of size $s$ have the same squared norm by symmetry, and each norm uses $P^{\otimes s}=n^{-s}\dd u$. The factor on the left tends to $1/s!$. Thus the cost of projecting a small error is bounded independently of $n$ for fixed $s$. When $H$ also depends on a random input independent of $U$, apply this estimate conditionally and integrate in that input.

\begin{lem}\label{unmarked}
If a field is local in \eqref{bulk} with an extra input of unmarked independent sites $U$, then taking $b_s^U$ gives a deterministic local family with $s$ additional nonroot arguments.
\end{lem}
\begin{proof}
We may approximate by a finite sum of products of functions of the passive differences with sums over ordered distinct sites of bounded continuous compactly supported kernels of their positions relative to the root. To justify density, in a fixed ball under the limiting Poisson law, polynomials of counts in finitely many disjoint continuity sets are dense in the $L^2$ of these counts. Indeed if a square-integrable function is orthogonal to every polynomial, its exponentially tilted expectation is entire in the tilts and has zero Taylor series at zero, so all its coefficients as a generating function are zero. Increasing finite partitions generate the local configuration. Factorial powers of counts give the indicated sums. Approximation of set indicators by continuous functions is valid by bounded moments of the local counts. Tensor products are dense with the passive volume variables. The approximations carry over to the binomial samples by local convergence and the uniform count moment bounds. For a root within fixed distance of a cube face the contribution of these bounded-window approximants tends to zero, since that event has probability $O(L^{-1})$.

For an ordered sum over $k$ sites, symmetrize its kernel. Only tuples involving all $s$ specified labels survive centering. If $k\ge s$ the coefficient before centering is the integral over $k-s$ remaining positions with factor
$(k)_s(N-s)_{k-s}/n^{k-s}$, where $(a)_j=a(a-1)\cdots(a-j+1)$ and $(a)_0=1$. If $k<s$ the coefficient vanishes. We write $[k]=\{1,\ldots,k\}$ and $[k]^l_{\ne}$ for ordered $l$-tuples of distinct members. In the bulk these integrals are fixed compactly supported kernels in relative positions up to a scalar with a limit. The boundary again has negligible norm. Apply Lemma~\ref{centering} to the new nonroot arguments and \eqref{contract} to the approximation error.
\end{proof}

\subsection{When the removed point belongs to a discrete sample}
Take the notation of Lemma~\ref{xu}. The root $x$ is independent of the base $U$ and targets $Y$. The target masses are functions of $(U,Y)$, with the conditional law \eqref{marks}. In the following lemma a field is symmetric in the base and is invariant under relabeling the marked targets. The extra arguments $z$ in its norm are passive.

\begin{lem}\label{transfer}
Suppose $H=H(x,z;U,Y)$ is local in $\|\cdot\|_{[p]}$ with input the marked targets $(Y_j,m_j)$ of Lemma~\ref{xu}. Then $b_s^U[H]$ is local in $\|\cdot\|_{[p+s]}$ with input the \emph{unmarked} targets, for every fixed $s\ge0$.
\end{lem}
\begin{proof}
When $s=0$, conditional integration in the base amounts, for local approximants, to averaging their marks under \eqref{marks}. On a fixed list the marks converge to independent exponentials, independently of the sites. Thus the result holds, by truncating the number of sites in the window and using \eqref{contract}. More explicitly, we may use approximants of the form
\begin{equation}\label{mon}
 H=g(x,z;Y)\,W_J,\qquad W_J=\prod_{a=1}^k m_{j_a},
\end{equation}
where $g$ is bounded and local, zero unless the passive arguments are in a fixed window and the local target count is bounded. Each $j_a$ is a specified rank in the list of targets in that window ordered by distance to the root. The term is zero if the list is too short. The polynomials themselves may be unbounded in the marks. They are intermediate $L^2$ approximants, and can be truncated to obtain bounded local functions. These approximants are dense. After count truncation, ordinary polynomials are dense for a finite product of exponential laws, by the Laplace transform argument in Lemma~\ref{unmarked} applied in a neighborhood of zero. Bounded continuous functions of positions times polynomials then suffice by tensor product density. The approximation transfers to finite $n$ by convergence of local lists and uniform bounds on all moments of a fixed number of normalized marks. For \eqref{mon}, $b_0^U$ simply multiplies $g$ by a scalar with a limit on each such list.
For the density assertion about marks, if a function in $L^2$ of independent exponentials is orthogonal to all polynomials, its integral against $\exp(\theta\cdot m)$ is analytic for $\operatorname{Re}\theta_j<1/2$ by Cauchy--Schwarz. Its derivatives at zero vanish. Analytic continuation in one coordinate at a time and uniqueness of Fourier transforms on the imaginary axes give zero for the function almost everywhere. For a fixed list of ranks with multiplicities $a_j$, the scalar at order zero is
\[
 \E_U W_J=\frac{n^k(n-1)!}{(n+k-1)!}\prod_j a_j!
      \longrightarrow\prod_j a_j! .
\]
Conditional on the target locations this follows from Lemma~\ref{xu}. The ranks here are chosen using locations alone.

\paragraph{Induction on the number of base variables.}
Assume the assertion has been proved for all smaller orders and for every finite number of passive arguments. This last quantifier will allow the induction to add spatial arguments.
For the induction step it suffices by \eqref{contract} to use \eqref{mon}. Fix $x,z,Y$, so the selected indices are fixed. For an ordered list $I=(a_1,\ldots,a_l)$ of distinct slots among $1,\ldots,k$, define
\begin{equation}\label{extendedH}
 H_I(w_1,\ldots,w_l)=g\,W_J
       \prod_{\alpha=1}^l\frac{\one_{B_{j_{a_\alpha}}}(w_\alpha)}{m_{j_{a_\alpha}}}.
\end{equation}
Each denominator cancels a factor of $W_J$, even when sites repeat. Set $c_{N,s}=(N)_s/n^s$. With $\sym$ denoting averaging over all permutations of the $s$ new arguments, we claim
\begin{equation}\label{recur}
\begin{split}
 c_{N,s}\, b_s^U[H]
 ={}&-\sum_{l=1}^{\min(s,k)}\binom{s}{l}c_{N,s-l}
       \sum_{I\in[k]^l_{\ne}}
 C_{u_1}\cdots C_{u_s}\,\sym\!
 \left[b_{s-l}^U[H_I(u_1,\ldots,u_l)]
              (u_{l+1},\ldots,u_s)\right].
\end{split}
\end{equation}
For $k=0$ the right side is zero. We derive the formula for $s\ge1$. Fix the passive variables and the targets, and let $a$ be a bounded symmetric canonical test of $s$ arguments. Apply \eqref{tilt} with the symmetric statistic
\[
 \sum_{(i_1,\ldots,i_s)\in[N+k]^s_{\ne}}
                   a(V_{i_1},\ldots,V_{i_s}).
\]
Its expectation on the independent sample is zero because integrating even one argument of $a$ gives zero. Multiply by $g$ and group the terms of the left side by the number $l$ of inserted points that occur.
\begin{itemize}
\item For $l=0$ the $k$ inserted integrations give the factor $W_J$. There are $(N)_s$ choices of the old labels. Their law is $n^{-s}\dd u$, so the result is $c_{N,s}\int a(u)b_s^U[H](u)\dd u$. We can center before pairing because $a$ is canonical.
\item For $l>0$, first choose the $\binom sl$ positions occupied by inserted points, then their ordered distinct slots $I$, and then the $(N)_{s-l}$ old labels. Each unused inserted slot contributes its cell volume. Each used slot contributes the indicator of its cell, integrated against volume, with no power of $1/n$. This gives exactly $H_I$, since its denominator cancels the volumes of the used slots. Integrating the old labels against probability gives $n^{-(s-l)}$. Thus the contribution for one choice of positions and $I$, summed over old labels, is
\[
 c_{N,s-l}\int a(u)\,
 b_{s-l}^U[H_I(u_1,\ldots,u_l)](u_{l+1},\ldots,u_s)\dd u .
\]
We used symmetry of the test to put the inserted slots first.
\end{itemize}
The sum of these expressions is zero. Centering all variables and symmetrizing on the right preserves the pairing with $a$, since both are self-adjoint projections fixing $a$. Bounded symmetric canonical tests are dense in that subspace by truncation followed by the same projections. Moving the $l>0$ terms to the other side proves \eqref{recur}. All pairings are finite at fixed $n$, as the volume factors are bounded by $n$ and all denominators have cancelled.

\paragraph{Control of the new arguments at large distances.}
It remains to check the induction hypothesis on $H_I$ in the full norm of its enlarged domain. For bounded $w_\alpha-x$ the membership indicators are approximable from the marked sites by Proposition~\ref{localloc}. The cells there are precisely the base cells by Lemma~\ref{xu}. Indeed, for almost every volume point, a locally converging sequence of target locations must eventually select the same member of a converging finite list whenever its limit belongs to that list. Unbounded polynomial factors may be truncated by their higher moment bounds. To pass to all $w$, write $a_j$ for the multiplicities in $J$ and $b_j$ for those in the selected slots. Integrating the square of \eqref{extendedH} in $w$ gives
\[
 |g|^2\prod_j m_j^{\,2a_j-b_j}.
\]
If one of the arguments belonging to site $j$ is required to be farther than $B$ from $x$, one factor $m_j$ is replaced by
$t_j=|B_j\setminus B_B(x)|$. This leaves only nonnegative powers, since $2a_j-b_j\ge1$ for any used site. For a selection window of radius $D<B$, averaging in the root yields
\begin{equation}\label{outcell}
 \E\sum_{j:\,\operatorname{dist}(Y_j,x)\le D}t_j
 \le \frac{|B_D|}{n}\E\int_Q
       \one_{\{|u-T(u)|>B-D\}}\dd u .
\end{equation}
For the inequality, integrate first in the root, which is independent of the base and the targets. A target at distance at most $D$ from the root whose cell contains $u$ farther than $B$ from that root must satisfy $\operatorname{dist}(u,T(u))>B-D$. For a fixed $u$, the set of eligible roots has $P$-measure at most $|B_D|/n$. Sum the cell integrals and use Fubini to obtain \eqref{outcell}. Here and in this estimate $\E$ includes the uniform root. The bound tends to zero uniformly for large $n$ by Lemma~\ref{mom}.

To see why the remaining mark factors do not invalidate this estimate, denote their product, after removing the one volume factor, by $R$. Its powers are nonnegative integers fixed by the two lists. For any selected rank $j$ use
\[
 \E[R t_j]\le(\E t_j)^{1/2}(\E[R^2 t_j])^{1/2}
           \le(\E t_j)^{1/2}(\E[R^2m_j])^{1/2}.
\]
Ranks are selected by location. The last factor is uniformly bounded by the Dirichlet moments conditional on all the locations. The first is controlled by \eqref{outcell}, setting the term to zero if the list is too short. The bounded $g$ restricts $z$ to a set of uniformly bounded volume. A union bound over $l$ coordinates therefore proves the full tail estimate in \eqref{bulk}. On a bounded window a truncated monomial times the cell indicators is approximable in the stated norm by the bounded-window argument of Proposition~\ref{localloc}. Removing truncation uses the same higher mark moments. These two estimates, first choosing the window and then the local approximant, give the hypothesis of the induction for $H_I$.

Apply the induction hypothesis at order $s-l$ with $w$ among the passive variables, then Lemma~\ref{centering} to the displayed centerings. The permutation average preserves the approximation property since a permutation is an isometry of the volume coordinates and there are finitely many terms. The coefficients $c_{N,j}$ tend to one for fixed $j$, so division by $c_{N,s}$ is harmless for $n$ large. Thus every term in \eqref{recur} is local with unmarked input. This closes the induction.

For example, take $k=s=1$ and $H=m_j$ for a selected target. Formula~\eqref{recur} reads
\[
 \frac{n-1}{n}\, b_1^U[m_j](u)
   =-\big(\PP_U\{u\in B_j\}-1/n\big).
\]
Here the site positions are fixed. Indeed the average over $u$ of the cell probability is $\E_U m_j/n=1/n$. Even though the masses have a Dirichlet distribution conditional on those positions, the first projection on a base point need not vanish.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{localkernels} for $b=2$]
Choose the root in any represented sample, call the remaining members of that sample $U$, and write $Y$ for the other sample. If $s$ more arguments of the root color and $t$ of the other color are retained, then $s+t=m-1$. The decomposition \eqref{hoe} gives exactly
\[
 f_n=b_t^Y\big[b_s^U[C_x F]\big],\qquad C_x F=f_U(x)-\int f_U\,\dd P=\phi(x).
\]
For the first identity, the integrations and centerings in $x,U,Y$ act on disjoint coordinates and commute. For the second, use the deletion costs of Lemma~\ref{xu}. The marked allocation determining $\phi$ has the joint law in Proposition~\ref{localloc}. Lemma~\ref{transfer} now gives locality with the unmarked $Y$ as input, and Lemma~\ref{unmarked} gives the desired deterministic locality. Replacing the marks by new independent random variables before applying $b_s^U$ would generally change the result, as the preceding example shows. For $m=1$, approximation by constants and $\int f_n\dd P=0$ imply $\|f_n\|_{[0]}\to0$ because the best constant is zero.
\end{proof}

\subsection{When the removed point is a site of a volume allocation}\label{sec:one}
For model 1 the remaining input is an ordinary unmarked sample. A site gradient can be read from a single allocation cell. To reconstruct the cost kernel from that gradient we must control spatial frequencies near zero.

\begin{lem}\label{palm}
For model 1 the vector $\nabla_1 F(x,U)$ is approximable in $\|\cdot\|_{[0]}$ by bounded local functions of the $n-1$ other sites $U$ relative to $x$.
\end{lem}
\begin{proof}
The gradient is $2\int_{T^{-1}(x)}(x-w)\dd w$ using the nearest lifts, and the cell has volume one. The contribution at distance greater than $B$ tends to zero uniformly in mean square by Jensen's inequality, exchangeability and Lemma~\ref{mom}. We describe why the remaining integral has a limit jointly with its local input when viewed from a typical site.
More precisely the squared error from the omitted part is at most
\[
 \frac4n\E\int_Q |T(w)-w|^2\one_{\{|T(w)-w|>B\}}\dd w
 \le C_p B^{-p}
\]
for every $p>0$, by the moment bound at exponent $p+2$. The bound is uniform in $n$. It remains to prove the assertion at fixed $B$.

Take a uniform volume origin independent of the configuration. Sum a bounded continuous test of the local configuration around a site and its truncated cell integral over all sites within distance one of that origin, and divide by $|B_1|$. The expectation differs from the test at a uniformly chosen label by $o(1)$. Indeed each interior site is counted with probability $|B_1|/n$, and the expected fraction of boundary sites is $O(L^{-1})$. For the torus the identity is exact for large $L$. This averaged test converges by Proposition~\ref{localloc} and its proof. On a fixed window the sites converge, and the target labels of almost all volume points converge along the joint realizations used there. Moving the ball of truncation changes only a vanishing volume. Uniform integrability follows from the local counts.

Under the resulting limiting law seen from a site (the Palm law), the truncated integral is determined by the site configuration relative to that site. To spell out the rooting step, let $\theta_y$ translate a configuration by $-y$ and recenter its allocation as well. For the stationary limiting pair, the measure
\[
 \E\sum_{y\text{ site}}\delta_{(y,\theta_y(\text{configuration},T_\infty))}
\]
is Lebesgue measure in $y$ times the probability law given by the above unit-ball average, by translation invariance and intensity one. To recover the rooted allocation from the rooted input, translate the latter back by an independent uniform $y$ in the unit ball, apply the volume-origin factor, and recenter. This agrees almost surely with the rooted allocation by the displayed product law. Conditioning on the rooted input and allocation shows that almost every auxiliary $y$ gives this same allocation, hence the allocation is measurable in the rooted input alone. This argument avoids evaluating a version of a factor on an exceptional set of configurations having a site at the origin. For a direct verification of the last measurability assertion, write $\mathcal Y$ for the rooted input, $\mathcal T$ for the rooted map, $\mathcal F$ for the volume-origin factor, and $Y$ for this independent uniform vector. Under the product law,
\[
 \mathcal T=\theta_Y\mathcal F(\theta_{-Y}\mathcal Y)
 \quad\text{almost surely}.
\]
For each bounded measurable test of $\mathcal T$, average the equality of the test values conditional on $(\mathcal Y,\mathcal T)$. The right side is a function of $\mathcal Y$ alone. A countable separating family of tests proves the assertion. The other points under the rooted law are Poisson, also seen directly by conditioning on the sampled label before passage to the limit. Bounded continuous local approximations in this law transfer to the finite systems by the joint convergence just proved. Removing the truncation proves the lemma.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{localkernels} for $b=1$]
Fix the order $m$. We first show that the low frequencies of the root of $f_n$ have negligible norm. If $\Pi_a$ denotes projection onto $I_a$ in the root coordinate, then \eqref{Aexact} yields
\begin{equation}\label{onelown}
 \sum_{e\in I_a}\|P_{m-1}A_{1,e}F\|_2^2
 =\frac{n-m+1}{n}\,m\binom nm n^{-(m-1)}
          \|\Pi_a f_n\|_{[m-1]}^2 .
\end{equation}
For each of the $\binom nm$ subsets, there are $m$ choices of the integrated label. For any one choice, Parseval on $I_a$ in that label gives $\|\Pi_a f_n\|_{[m-1]}^2/n^{m-1}$, since all the other labels are integrated against $P$. This yields the displayed factor.
The coefficient on the right of \eqref{onelown} is asymptotic to $n/(m-1)!$. On the left, substitute $A=D-B$. After dividing by $n$, the $D$ contribution tends to zero in the successive limits $n\to\infty$, $a\downarrow0$, by \eqref{response}, $S_a/n\le C a^{d-4}$ and \eqref{stressvan} for the reversed unit-mass allocation. The $B$ contribution is at most $C m J_a/n\le C m a^{d-2}$ by \eqref{Best}. Thus
\begin{equation}\label{onelow}
 \lim_{a\downarrow0}\limsup_n\|\Pi_a f_n\|_{[m-1]}=0.
\end{equation}
Also $\|f_n\|_{[m-1]}$ is bounded for fixed $m$ by $\binom nm n^{-(m-1)}\|f_n\|_{[m-1]}^2\le\Var F\le Cn$.
For the $B$ estimate specifically, $\|P_{m-1} B_{1,e}F\|_2^2\le m\|B_{1,e}F\|_-^2$ by the definition of the norm. Sum and divide by $n$ to get at most $Cm \mathcal E(F)J_a/n^2$. Thus it is important here that $m$ is fixed.

Let $K_A$ act in the root variable by convolution with $\rho_A$ on the extension, even reflection on the cube. For any fixed $A$,
\begin{equation}\label{highpass}
 (I-K_A)F(x,U)=-\int \rho_A(v)\int_0^1
               v\cdot\nabla_1 F^{\rm ext}(x+tv,U)\dd t\dd v .
\end{equation}
Here only the root is extended, and the chain rule reflects the gradient on the cube. This line-segment identity holds almost everywhere by Lipschitz continuity and Fubini's theorem. The right side is local with unmarked input in the sense of \eqref{bulk}. Indeed, use the approximation from Lemma~\ref{palm} at $x+tv$. For the cube, after folding, the density of a translated uniform root is at most $2^d$ times uniform for large $L$ and fixed $A$. Therefore the error in \eqref{highpass} is bounded in $L^2$ by $C_d A$ times the gradient approximation error. On the part within distance $A$ of a face the integral of a bounded approximant can be discarded at cost $o(1)$ in norm. In the interior the integrated approximant is a bounded function of a fixed window about $x$, with almost sure continuity obtained by integration or by $L^2$ cylinder approximation.
To quantify the boundary step, one coordinate of a uniform root shifted by a fixed vector and folded into $[0,L]$ has density bounded by $2/L$ for a shift of size at most $A<L$. Taking the product over coordinates gives the stated bound. With a fixed bounded approximant of supremum $M_1$, discarding the boundary strip costs at most $C A M_1(A/L)^{1/2}$ in $L^2$. In the interior, a local function of sites in a ball of radius $R$ about $x+tv$ only sees the ball of radius $R+A$ about $x$. Integration preserves almost sure continuity by Fubini and bounded convergence, using continuous local approximants as in Lemma~\ref{palm}.

The mean in $x$ of \eqref{highpass} is zero because $K_A$ preserves volume averages, as is also seen from its Fourier multiplier. The difference $I-K_A$ also annihilates functions constant in $x$. Hence
\[
 b_{m-1}^U[(I-K_A)F]=(I-K_A)b_{m-1}^U[C_x F]=(I-K_A)f_n.
\]
The first expression is local by Lemma~\ref{unmarked}. For the remainder use the absence of a constant mode of $f_n$ in $x$ to get
\[
 \|K_A f_n\|_{[m-1]}^2\le\|\Pi_a f_n\|_{[m-1]}^2+
  \sup_{|\xi|>a}|\wh\rho(A\xi)|^2\|f_n\|_{[m-1]}^2 .
\]
Choose $a$ small by \eqref{onelow}, then choose $A$ large at this fixed $a$. Thus the limiting upper error of the local approximation tends to zero. Centering again handles $m=1$.
\end{proof}

\section{High-dimensional normality and the limiting variance}\label{sec:clt}
For a vector $\mathbf r=(r_1,\ldots,r_b)$ of nonnegative integers with $m=\sum_c r_c\ge1$, choose a root in the first represented color and write $f_{n,\mathbf r}$ for the kernel in Proposition~\ref{localkernels}. It has a unique relative-position limit $h_{\mathbf r}\in L^2((\R^d)^{m-1})$ in the following precise sense. For any fixed bounded continuous compactly supported $g$,
\begin{equation}\label{rel}
 \lim_n\|f_{n,\mathbf r}-g([z-x])\|_{[m-1]}
 =\|h_{\mathbf r}-g\|_{L^2((\R^d)^{m-1})}.
\end{equation}
Indeed, norms of any two fixed approximants and their difference converge to their Euclidean norms by integration over the root, since the boundary layer occupies a vanishing fraction. Approximants of vanishing error are therefore Cauchy, and taking limits gives \eqref{rel}. In particular $h_{\mathbf r}$ is common to both domains, and equals zero for $m=1$.
Explicitly, if $g_i$ has limiting upper error $\delta_i\to0$, then $\|g_i-g_j\|_2\le\delta_i+\delta_j$ by the triangle inequality after taking $n\to\infty$. Let $h_{\mathbf r}$ be the $L^2$ limit. For fixed $g$ the upper and lower limits of the left side in \eqref{rel} differ from $\|g_i-g\|_2$ by at most $\delta_i$. Sending $i\to\infty$ proves the equality, and density determines $h_{\mathbf r}$ uniquely.

Orthogonality, \eqref{order} and \eqref{rel} give
\begin{equation}\label{varianceformula}
 \lim_{n\to\infty} n^{-1}\Var F
 =\sigma_{d,b}^2
 :=\sum_{|\mathbf r|\ge2}\frac{\|h_{\mathbf r}\|_2^2}{\prod_c r_c!}<\infty .
\end{equation}
For each fixed multi-index the finite variance contribution divided by $n$ is $n^{-m}\prod_c\binom{n}{r_c}\|f_{n,\mathbf r}\|_{[m-1]}^2$. This proves the asserted normalization and explains the factorials.
Indeed $n^{-r_c}\binom n{r_c}\to1/r_c!$. For a fixed order cutoff one can take the limit in this finite sum using \eqref{rel} with $g=0$. The discarded nonnegative terms have vanishing limiting upper sum by \eqref{order}. The bound $\Var F\le Cn$ ensures finiteness.

\subsection{A central limit argument for bounded windows}
For $m\ge2$, approximate the kernel by a bounded compactly supported function of relative positions, symmetrize within colors, and center in all its variables. These two operations are orthogonal projections fixing the true kernel, so do not increase the error. Although one variable has been designated as the root, the norm in \eqref{bulk} is a scalar multiple of the symmetric $L^2(P^m)$ norm. Thus permutations moving the root within its color are isometries as well. By orthogonality of the sums, \eqref{order} and \eqref{rel} imply that $F^\circ/\sqrt n$ is approximable to arbitrary accuracy in limiting $L^2$ norm by fixed finite linear combinations of sums of these kernels divided by $\sqrt n$. Each sum is over all subsets of the indicated colors and sizes.

We give the normal approximation argument to account for fixed sample sizes and the centering of the kernels. For each fixed such linear combination the variance has a limit. To check this, symmetrized kernels still have bounded diameter of support and have fixed bulk expressions in relative coordinates when $L$ is large. In the torus this follows by lifting a bounded cluster to a common Euclidean chart. Centering changes their norms by $o(1)$ by Lemma~\ref{centering}. The variance calculation leading to \eqref{varianceformula} now applies also to finite combinations, after adding together kernels with the same vector of color counts. In the proof of the order tail in Proposition~\ref{bound} the cutoff was sent to infinity. In the next calculation it stays fixed.

We spell out the cumulant argument. For bounded random variables $U_1,\ldots,U_k$ the joint cumulant is
\[
 \kappa(U_1,\ldots,U_k)=
 \sum_{\mathcal P} (|\mathcal P|-1)!(-1)^{|\mathcal P|-1}
       \prod_{B\in\mathcal P}\E\prod_{i\in B}U_i ,
\]
where the sum runs over partitions of $\{1,\ldots,k\}$. It is the mixed derivative at zero of $\log\E\exp(\sum_i t_iU_i)$. The formula gives multilinearity, and the derivative vanishes if the variables separate into two independent groups, since the logarithm then splits into a sum.
Before division by $\sqrt n$, every fixed cumulant of order $k\ge2$ is $O_k(n)$. Expand by multilinearity over tuples of $k$ labeled subsets. The intersection graph has the labeled subsets as vertices, with two vertices adjacent exactly when their subsets share a sample label. A disconnected graph separates the variables into independent groups, so its joint cumulant vanishes. For a connected pattern with $p$ distinct labels, we bound it by $C_k n^{-(p-1)}$. Here are details. A kernel on $m$ labels before centering is bounded and supported on configurations of diameter at most a fixed $D$. In the expansion of its centering, a term retaining $j\ge1$ labels is bounded by
\[
 C n^{-(m-j)}\one_{\{\text{retained positions have diameter at most }D\}},
\]
by integrating the other variables. If $j=0$, the bound is $C n^{-(m-1)}$. In a joint moment, connect all retained labels within each subset. If the resulting graph on the $p$ labels, including isolated ones, has $c$ components, integration along a spanning forest costs at most $C n^{-(p-c)}$. Restoring each original subset can reduce the component count by at most $m-j$ for $j\ge1$ and $m-1$ otherwise. The explicit powers of $n^{-1}$ therefore supply the remaining $c-1$ powers for a connected pattern.
For the forest estimate, choose one vertex freely in each component. Every other vertex must be within $D$ of its parent, which has conditional probability at most $|B_D|/n$ under the independent sampling law. Reveal a parent before its children. There are $p-c$ such constrained vertices. To restore a subset with $j\ge1$ retained vertices the retained ones are already connected and at most $m-j$ new edges are needed. With $j=0$ a tree of $m-1$ edges suffices. This proves the power count also when some labels have disappeared from every retained term.

For a product of moments in the cumulant formula, apply the same estimate to each connected component within each moment. A component on $q$ labels contributes $q-1$ powers. The sum of these exponents is at least $p-1$, since the union of their spanning trees connects the original pattern. This proves the bound. There are finitely many patterns for fixed orders, each with $O(n^p)$ labelings. Consequently the normalized cumulant of order $k>2$ is $O_k(n^{1-k/2})$ and tends to zero. For a fixed moment order, expanding the exponential of the log moment generating function at zero writes the moment as a sum over partitions of products of cumulants. Singletons vanish by centering. In the limit only partitions into pairs remain, giving precisely the Gaussian moments with the limiting variance. The Gaussian law is determined by its moments, since its moment generating function is finite near zero. This proves convergence to a centered normal, allowing zero variance at this stage. The $L^2$ approximation transfers this convergence to $F^\circ/\sqrt n$ by testing against bounded Lipschitz functions, since the limiting standard deviations of the approximants converge to $\sigma_{d,b}$.
More explicitly, if $X_n=F^\circ/\sqrt n$ and the finite approximation is $Y_n$ with $\limsup_n\|X_n-Y_n\|_2\le\delta$, then the reverse triangle inequality bounds the distance of the limiting standard deviations by $\delta$. For a one-Lipschitz test the first replacement costs at most $\delta$ in upper limit and the replacement of the Gaussian limit costs at most $\delta\E|G_1|$ by using the same standard normal. Let $\delta$ tend to zero.

\subsection{Strict positivity}
A local test of the cost detects a pair of nearby sites. We give the details because a variance upper bound and a central limit argument alone would allow a degenerate answer.

\begin{lem}\label{positive}
For either model and $d\ge5$ there exists $c_d>0$ such that $\Var F\ge c_d n$ for all sufficiently large $n$.
\end{lem}
\begin{proof}
Condition on the first sample, now called the sites $x_1,\ldots,x_n$. For $b=1$ the conditional cost is the unit-mass allocation cost. For $b=2$ its conditional mean is the mean allocation cost with Dirichlet masses by Lemma~\ref{xu}. Denote the allocation cost for fixed masses by $G$. For its cell $B_i$ write $\bar w_i$ for the barycenter in the lift nearest $x_i$, so that
$\nabla_i G=2m_i(x_i-\bar w_i)$ by the competitor argument of \eqref{gradient}. Specifically, for a bounded test $D$ of the sites,
\[
 \E[FD]=\E\big[D\,\E(F\mid x_1,\ldots,x_n)\big]=\E[GD],
\]
where the last expectation uses sites and independent marks. In model 2 this follows by orienting \eqref{oneedge} from the other sample to these fixed sites. In model 1 the marks are identically one. We can therefore integrate $G$ by parts for each fixed vector of masses before averaging.
The order of these operations is justified as follows. For fixed $n$, moving a site of mass $m_i$ by distance $h$ changes the value by at most $2\diam(Q)m_i h$. Also $0\le G\le n\diam(Q)^2$ and $m_i\le n$. These estimates give finite integrals and permit Fubini for all bounded smooth test fields used below. In particular no differentiation of a random cell boundary is required.

\paragraph{Varying the separation.}
Fix $0<r<1/4$. For a pair at distance $s\in[r,2r]$, choose lifts $x_i=z+s u/2$, $x_j=z-s u/2$, $|u|=1$. Keep the masses and all other sites fixed. Vary the signed separation $t$ from $-s$ to $s$, using these formulas with $s$ replaced by $t$. Write
\[
 G(t)=\tfrac14(m_i+m_j)t^2-\Psi(t).
\]
The function $\Psi$ is a supremum of affine functions of $t$. Indeed one may choose arbitrary feasible allocations together with lifts of the volume points assigned to these two sites. On the torus minimizing over lifts gives precisely the geodesic cost. In the cube use the original volume points. For an optimizer at $s$ the corresponding slope is
\[
 A_s=\int_{B_i}u\cdot(w-z)\dd w-\int_{B_j}u\cdot(w-z)\dd w.
\]
Here and below a cell integral uses the indicated lifts. Define $A_{-s}$ by the same rule at $-s$.
For example the term of the cost assigned to $i$ is
\[
 \int_{B_i}|w-z|^2\dd w-t\int_{B_i}u\cdot(w-z)\dd w+m_i t^2/4
\]
when this plan and its lifts are held fixed. The other moving site has the opposite linear sign. This proves the formula for the slope. Feasible plans are defined by their marginals even at $t=0$, when the two labeled sites coincide. In the cube the moving points stay on their original segment. In the torus the choice of lifts is part of the competitor, and minimizing over them recovers shortest distances.

At $s$, the two lifted cells lie on opposite sides of a price hyperplane perpendicular to $u$. This follows by comparing each site to the chosen copy of the other site, so
In fact comparing the two priced squared distances gives the threshold $u\cdot(w-z)=(q_i-q_j)/(2s)$. Lift each volume point to a nearest copy relative to its assigned site. Its comparison with the indicated copy of the other site is valid since the minimum over all copies is no larger. For the exchanged plans the two linear integrals change by $-ag$ and $ag$ respectively. At $t=0$ the two costs per unit mass are identical for a fixed lift, so the intercept does not change. Evaluating the exchanged affine function at $-s$ and the original affine function from $-s$ at $s$ gives
\[
 \Psi(-s)\ge \Psi(s)-2s A_s+2sag,\qquad \Psi(s)\ge \Psi(-s)+2s A_{-s}.
\]
Hence $A_s-A_{-s}\ge ag$. Conditional on the positions, interchangeability of the masses gives $\E_m A_{-s}=-\E_m A_s$ by exchanging the two labels. The subscript denotes expectation over masses. Since $\E m_i=1$, for almost every configuration
\begin{equation}\label{radial}
 \E_m[(\nabla_i G-\nabla_j G)\cdot u]
   =2s-2\E_m A_s\le 2s-\E_m[ag].
\end{equation}
The exchange is needed even though the desired test depends only on positions.
For the equality in \eqref{radial}, the component of the gradient difference along $u$ is $(m_i+m_j)s-2A_s$ before averaging. The sign relation for $A_{-s}$ concerns its expectation over the two exchangeable marks. Pointwise the two marks can be different.

\paragraph{A lower bound on the barycenter separation.}
Choose a smooth nonnegative function $\chi$ supported in $(1,2)$, positive on some subinterval, and put $\chi_{ij}=\chi(s/r)$. For fixed $r$ and large $n$, $\E\chi_{ij}\asymp r^d/n$ with constants independent of $r$. Under the probability law tilted by $\chi_{ij}/\E\chi_{ij}$, both masses lie in $[1/2,2]$ with probability bounded below uniformly for large $n$, by \eqref{marks} or unit masses. Set $B=r^{-\alpha}$ where $0<\alpha<1/(d-1)$. With tilted probability at least a fixed $c>0$, both masses are in this interval and at least half of each cell volume is within distance $B$ of its site. Indeed, for a fixed $i$ let $T_i$ be its cell volume at distance greater than $B$ and $N_i$ the number of other sites within $2r$. Averaging the index $j$ over all $n-1$ choices and using $0\le\chi_{ij}\le\|\chi\|_\infty\one_{\{s<2r\}}$ gives the first inequality below. We will derive the second from Lemma~\ref{mom}.
\[
 \E[\chi_{ij}T_i]\le\frac{C}{n-1}\E[N_iT_i]
 \le \frac{C_p}{n-1} B^{-p}.
\]
Here $p>0$ is arbitrary. To verify the second bound, condition on $x_i$. The count $N_i$ is binomial with success probability at most $|B_{2r}|/n$, so $\E N_i^2\le C$ uniformly. Exchangeability and Lemma~\ref{mom} give
\[
 \E T_i=\frac1n\E\int_Q\one_{\{|w-T(w)|>B\}}\dd w\le C_h B^{-h}
\]
for any fixed $h>0$. Since $T_i\le m_i$, two applications of Cauchy--Schwarz yield
\[
 \E T_i^2\le\E(m_i T_i)
 \le(\E T_i)^{1/2}(\E[m_i^2 T_i])^{1/2}
 \le(\E T_i)^{1/2}(\E m_i^3)^{1/2},\qquad
 \E(N_i T_i)\le(\E N_i^2\,\E T_i^2)^{1/2}.
\]
Take $h=4p$. Divide the estimate for $\E(\chi_{ij}T_i)$ by $\E\chi_{ij}\ge c r^d/n$. This last lower bound follows by restricting $x_i$ to an interior region of positive volume fraction and $x_j$ to the subannulus where $\chi$ is bounded below. The tilted mean of $T_i$ is at most $C_p r^{\alpha p-d}$, and the same holds for $T_j$. Choose $p>d/\alpha$ and then $r$ sufficiently small. By Markov's inequality the tilted probability that either tail exceeds $1/4$ is then smaller than half the lower bound for the mass event. On that event each mass is at least $1/2$, so the claimed intersection has positive tilted probability uniformly for large $n$.

On this event each lifted cell has volume at least $1/4$ in a radius-$B$ ball on its side of the plane. A slab of width $\delta$ in such a ball has volume at most $C_d\delta B^{d-1}$. Taking $\delta=c_d B^{1-d}$ small shows that a fixed positive volume of each cell has distance at least $\delta$ from the plane. Hence $ag\ge c'_d B^{1-d}$. Since $ag\ge0$ everywhere and $\alpha(d-1)<1$, \eqref{radial} implies, for some fixed sufficiently small $r$,
\begin{equation}\label{pairneg}
 \E\big[\chi_{ij}(\nabla_i G-\nabla_j G)\cdot u\big]\le -c_r/n .
\end{equation}
Indeed take $\delta$ so the slab has volume at most $1/8$. At least $1/8$ of each cell then lies at distance at least $\delta$ on its side. Dividing its signed first moment about the plane by $m_i\le2$ gives a barycenter distance at least $\delta/16$ and likewise for $j$. Since $a\ge1/2$, this gives the lower bound for $ag$. In the tilted expectation, $2s\le4r$ while the subtracted term is at least a fixed multiple of $r^{\alpha(d-1)}$. Fix $r$ small enough that the latter exceeds $4r$ by a positive amount and multiply by $\E\chi_{ij}$.

\paragraph{A test with controlled variance.}
For each unordered pair put the vector $\chi_{ij}u$ in coordinate $i$ and its negative in coordinate $j$, zero elsewhere, and let $V$ be the sum of these fields. Integration by parts on the torus has no boundary term. On the cube, multiply each pair field by $\zeta(x_i)\zeta(x_j)$, where $0\le\zeta\le1$ vanishes at the boundary, equals one at distance at least one from it, and has uniformly bounded derivatives. Inequality \eqref{pairneg} still holds with a smaller constant. In fact the upper bound in \eqref{radial} keeps its nonpositive term on the good event away from the boundary, and the tilted probability of the discarded layer is $O(L^{-1})$.
Indeed under the tilt the chance that $x_i$ is in a unit boundary layer is bounded by
\[
 \frac{\PP\{x_i\text{ in layer}\}\,\|\chi\|_\infty |B_{2r}|/n}{\E\chi_{ij}}
   \le C/L.
\]
The same holds for $x_j$. A smooth cutoff is obtained by taking a product of one-dimensional cutoffs at the faces. The pair fields extend smoothly by zero at collisions and at nonunique nearest lifts because $\chi$ is supported away from both for large $L$.
Write $D=\Div V$ on the product space of the sites. Each pair contribution has mean zero by integration by parts, is bounded by $C_r$ and is supported on an event of probability $O_r(1/n)$. Disjoint pairs are independent and two distinct overlapping pairs are simultaneously active with probability $O_r(n^{-2})$ by conditioning on their shared position. Thus $\E D^2=O_r(n)$. Finally the conditional mean identity, integration by parts and \eqref{pairneg} give
\[
 \E[F^\circ D]=\E[GD]=-\E[\nabla G\cdot V]\ge c'_r n.
\]
Cauchy--Schwarz proves the lemma.
In detail, the $O(n^2)$ diagonal and $O(n^3)$ overlapping terms contribute at most $C_r(n^2/n+n^3/n^2)$ to $\E D^2$. The gradient pairing adds $\binom n2$ terms of one sign after taking expectations, each with absolute value at least a fixed multiple of $1/n$ by \eqref{pairneg} with the indicated boundary adjustment. Since $\E D=0$, we get $\Var F\ge(\E[F^\circ D])^2/\E D^2\ge c_d n$.
\end{proof}

Finally $F^\circ/\sqrt n=n^{1/2+2/d}C_{n,b}^\circ$ by \eqref{norm}. Equation \eqref{varianceformula} gives convergence of the second moments and the same constant on both domains. Lemma~\ref{positive} makes the limiting Gaussian nondegenerate. This proves \eqref{high} and completes the proof of Theorem~\ref{main}.

\par\medskip
\noindent\begin{minipage}{\linewidth}\small\textbf{Use of computational tools.} The arguments and exposition were developed primarily by OpenAI's ChatGPT under the contributor's direction. Computer checks of finite examples were used to test identities during drafting. The proofs do not depend on the computations. The manuscript has not been formally verified or independently refereed.\end{minipage}

\end{document}